\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Separating a radial conformal metric from a shared scalar potential},
 pdfauthor={Lin Tao},pdfsubject={Sharp point and finite-exposure stability from two-mass boundary ramps}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\D}{\delta_{\mathrm D}}
\newcommand{\Ptwo}{\mathcal P^2}

\title{Separating a radial conformal metric from a shared scalar potential\\
\large Sharp point and finite-exposure stability from two-mass boundary ramps}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{27 December 2026 (Revision 5)}
\begin{document}
\maketitle
\begin{abstract}
A conformally coupled massive scalar field on a static radial conformal Minkowski exterior sees a reduced potential mixing geometry with a scalar mass shift. For one prescribed causal finite-energy boundary ramp per species and two nearby known mass-squared values, we prove sharp minimax conformal-factor laws under fixed $C^2$ caps, calibrated collars and a within-world shared mass shift. For continuous traces with bounded error $\delta$ the sup risk is of order $\min\{1,\sqrt{\delta/\Delta}\}$; with at most $n\ge4$ predetermined tags per species it is $\min\{1,\max(n^{-2},\sqrt{\delta/\Delta})\}$, where $\Delta>0$ is the mass-squared gap. For a predetermined list with a hard total budget $N\ge1$ of independent Gaussian scalar readings with known standard deviation $\sigma$, the expected sup risk is of order $\min\{1,\max(N^{-2},[\log(e+M)/M]^{2/9})\}$, where $M=N\Delta^2/\sigma^2$ and the statistical term vanishes at zero noise. Constants are uniform on joint parameter paths; lower bounds require fixed perturbation slack in the target. An exact nonlinear causal Wronskian controls the signed anchored second primitive; gap-normalized cubic interpolation avoids gap amplification of the grid remainder. Localized physical compensation produces compact primitives and $O(\Delta h^5)$ nonlinear tails, allowing a light-window information lower bound for arbitrary fixed lists. Borsuk--Ulam aliases give an exact identical-law floor. Integer shared-grid repeats and measurable physical fitting match the statistical and sampling terms. For arbitrary measurable randomized adaptive queries at positive noise, the logarithmic statistical rate remains sharp when $M\to\infty$ and $M/\log(e+M)\le c_{\rm reg}N^9$ for fixed $c_{\rm reg}>0$. Dense compensated signs with an extra zero moment yield a uniform nonlinear remainder of order $\Delta h^5$ and a joint transcript relative entropy of order $Mh^{10}$ to a coordinate experiment. Full-transcript posterior factorization and a predictable martingale evidence bound force simultaneous recovery failure. A deterministic design supplies the matching upper. The exponent is classical; persistence of the logarithm under feedback in this physical oracle is the new result. The adaptive finite-sampling floor remains open here, including at zero noise. At fixed known causal trailing window width $0<w\le L$ in $y=t/2$, deterministic averages instead give continuous risk $\min\{1,(\delta/\Delta)^{2/5}\}$ and finite risk $\min\{1,\max(n^{-2},(\delta/\Delta)^{2/5})\}$ for $n\ge1$ tags per species, with width-dependent constants. An exact signed third-primitive identity, calibrated switch regularity, gap-normalized degree-four interpolation and compensated physical aliases prove both bounds. The Gaussian claims concern point readings only; no shrinking-width crossover or detector model is included.
\end{abstract}

\section{Introduction}
A distinction between geometry and matter is meaningful in an inverse problem only after the admissible geometry, nuisance and measurement are specified. For a single conformally coupled scalar species in four spacetime dimensions, the transformation to a flat wave equation can combine a static conformal factor and a scalar mass shift into a single effective potential. In this setting a geometric perturbation may be exactly invisible if the matter potential is adjusted. A second known mass breaks that algebraic ambiguity, but near degeneracy of the masses may make recovery ill-conditioned. The central question here is how severe that ill-conditioning is for one actual boundary drive per species, first with a continuous record on a finite interval and then with finitely many scalar readouts under bounded deterministic error or independent scalar Gaussian noise, including arbitrary randomized feedback in the positive-noise statistical regime.

The causal transformation kernel and local recovery of a half-line potential from its dynamical response are established boundary-control tools. In particular, Mikhaylov and Mikhaylov \cite{MM} derive the traveling-wave formula and response in preprint Section 3, equations (3.7)--(3.10), with local inverse length $T$ determined by data through time $2T$. Their displayed control domain requires vanishing initial derivatives, whereas our ramp has a nonzero right derivative at the initial wavefront. Avdonin and Mikhaylov \cite{AM,AME} connect local dynamical and spectral formulations, including integrated amplitudes. Weak-norm uniform inverse stability is also an established theme in spectral inverse problems; for example, Savchuk and Shkalikov \cite{SS1,SS2} study regularized spectral data and the Sobolev norm of a potential primitive. Those settings are not the signed second-primitive supremum norm of a finite ramp record. Liimatainen and Oksanen \cite{LO} give time-dependent non-isometric Lorentzian examples with identical restricted wave boundary data, including conformal Minkowski examples. Their geometric and data contracts are different.

Our contribution is a joint sharp uncertainty law under the static radial two-mass contract below, rather than a new claim of full-response uniqueness, conformal covariance, or the Volterra method itself. The experiment in the mathematical model uses a ramp, not an impulse: convolution with a distributional impulse kernel is a proof device only. We give a self-contained argument, including endpoint regularity and the exact nonlinear compensation needed when the mass gap tends to zero. The preceding revision of this work (Rev1, 27 December 2026) established the continuous-ramp law and the exact nonlinear primitive estimate retained below. The retained finite-tag result, Theorem~\ref{thm:finite}, treats a different observation contract: finitely many scalar values, rather than the full continuous trace or response operator. In contrast to full dynamical and spectral data in \cite{MM,AM,AME,SS1,SS2}, it proves both a uniform sampling remainder independent of the shrinking mass gap and an exact lower obstruction for every predetermined menu. The topological tool in the lower bound is the classical Borsuk--Ulam theorem \cite{Borsuk}; neither that theorem nor polynomial interpolation is claimed as new. The distinct physical compensation for the shared-nuisance model makes the obstruction exact. The fixed-design result, Theorem~\ref{thm:gaussian}, keeps the same forward map but imposes a hard total scalar count across both species and independent known-variance Gaussian readings. It proves a joint expected sup-loss law including the exact finite-menu floor and the logarithmic statistical term. The derivative exponent $2/9$ has the classical regression precedent of Stone \cite{Stone}; the contribution is the gap-uniform law for this nonlinear physically coupled inverse experiment, not the generic exponent. Theorem~\ref{thm:adaptive} enlarges the policy class to arbitrary randomized causal queries and proves that feedback cannot remove the logarithm in the statistical regime. Its hard family is dense and fixed independently of the policy, rather than selected from light windows of a fixed list. The extra signed moment and closed-triangle spatial derivative permit a uniform comparison of the complete nonlinear experiment to a coordinate oracle; the latter's simultaneous-recovery lower bound is proved by factorizing the posterior and controlling predictable likelihood evidence. The relation to adaptive sensing in \cite{Bull,Castro,MalloyNowak} is discussed in Section~\ref{sec:adaptive}. Theorem~\ref{thm:boxcar} now replaces each point observation by a known fixed-width causal normalized average. Its sharp deterministic rate follows from an integrated nonlinear pair equation and calibrated collar regularity. The shifted-sum inversion has a nonperiodic precedent in Johnstone and Raimondo \cite{JR}; the new law is specific to the physical shared-nuisance contract. The literature comparison is focused, not an exhaustive priority assessment.

\section{Physical model and measurement contract}\label{sec:model}
Use signature $(-,+,+,+)$ and units in which the speed of light is one. Consider the exterior $r\ge R>0$ with
\begin{equation}
 g=\Omega(r)^2\bigl(-\dd t^2+\dd r^2+r^2\dd\omega^2\bigr).
\end{equation}
Here $\dd\omega^2$ denotes the unit-sphere metric. Write $x=r-R$ and, henceforth, regard $\Omega$ and the scalar mass shift $V$ as functions of $x\ge0$. The unknown shell is $0\le x\le L$ with $L>0$. Fix collars of positive width at both endpoints, with a nonempty free interior. On both collars and for $x\ge L$, $\Omega=1$ and $V=0$; the radial and temporal coordinates are calibrated by this model and the inner collar. Both functions are real $C^2$ with fixed uniform $C^2$ caps, $\Omega$ uniformly bounded below by a positive constant, and a fixed positive lower bound for the total mass squared. Near-flatness may be included in the fixed caps. For the sharp lower bound the prior contains a sufficiently small fixed $C^2$ neighborhood of $(1,0)$ restricted to supported interior perturbations, or the corresponding neighborhood of a smooth admissible base. This explicit slack is needed only for the lower bound. Let the recovery target $T\subset[0,L]$ be the full shell or a fixed subregion containing an open interval of the free perturbation region.

Fix $\mu_0>0$, $\Delta_0>0$, and
\begin{equation}
 \mu_1=\mu_0+\Delta,\qquad 0<\Delta\le\Delta_0 .
\end{equation}
The $\mu_j$ are mass-squared parameters. In one world the two real spherically symmetric fields experience the same $V$, although $V$ need not agree between competing worlds. Each solves
\begin{equation}
 (\Box_g-\tfrac16\operatorname{Scal}(g)-\mu_j-V)\Phi_j=0.
\label{eq:kg}
\end{equation}
The four-dimensional conformal covariance identity is
\begin{equation}
 (\Box_g-\tfrac16\operatorname{Scal}(g))\Phi
 =\Omega^{-3}\Box_\eta(\Omega\Phi).
\end{equation}
For completeness, with $\sigma=\log\Omega$, the conformal formulas in this signature are
$\Box_g\Phi=\Omega^{-2}(\Box_\eta\Phi+2\partial^a\sigma\,\partial_a\Phi)$ and
$\operatorname{Scal}(g)=-6\Omega^{-2}(\Box_\eta\sigma+\partial^a\sigma\,\partial_a\sigma)$, with contractions in $\eta$. Expanding $\Box_\eta(\Omega\Phi)$ proves the identity. Multiplying \eqref{eq:kg} by $\Omega^3$ gives
$\Box_\eta\psi_j-\Omega^2(\mu_j+V)\psi_j=0$ for $\psi_j=\Omega\Phi_j$.
For the s-wave, $(r\psi)_{rr}=r(\psi_{rr}+2\psi_r/r)$. Hence $w_j=r\Omega\Phi_j$ obeys the exact half-line equation
\begin{equation}
 w_{j,tt}-w_{j,xx}+q_j(x)w_j=0,\qquad
 q_j=b(\mu_j+V),\quad b=\Omega^2.
\label{eq:reduce}
\end{equation}
In particular,
\begin{equation}
 q_1-q_0=\Delta b.\label{eq:gap}
\end{equation}
No derivative of the conformal factor remains in the reduced potential. The exterior potential for each species is the positive constant $\mu_j$, not zero. The physical caps imply a common bound $\norm{q_j}_{C^2([0,L])}\le Q$ independent of $\Delta$.

\subsection{The finite ramp and the calibrated trace}
The fields have zero past and no incoming exterior component. At the calibrated sphere prescribe
\begin{equation}
 \Phi_j(R,t)=f(t)/R,\qquad f(t)=t\quad(0\le t\le 2L).
\end{equation}
For $t<0$ set $f=0$; for later times take a fixed smooth taper of $t$ to zero, for instance $f(t)=t\kappa(t)$ for $t\ge0$ with $\kappa=1$ up to $2L$ and compact support. This continuous compactly supported drive is in $H^1(\R)$; its derivative has a known jump at zero. It gives $w_j(0,t)=f(t)$. Since the collar fixes $\Omega=1$ and $\Omega'=0$, the proper time is $t$ and the positive-$r$ unit normal is $\partial_r$ at the sphere. Thus the exact physical readout calibration is
\begin{equation}
 w_{j,x}(0,t)=R\partial_r\Phi_j(R,t)+f(t)/R.
\label{eq:cal}
\end{equation}
If one uses the opposite normal, its sign is known. Define the potential-dependent ramp map
\begin{equation}
 F(q_j)(t)=w_{j,x}(0,t)+f'(t),\qquad 0\le t\le2L,
\label{eq:F}
\end{equation}
using the right-hand convention at zero. The known direct term $-f'$ is subtracted; no differentiation of noisy observations is required. Subtraction of any known background trace likewise leaves differences unchanged. The kernel construction in Section~\ref{sec:kernel} shows the potential-dependent trace is continuous including the time endpoints.

The actual solution has finite classical energy on each finite time slice. In the representation proved below the leading term $f(t-x)$ has square-integrable weak first derivatives; the causal tail integral has bounded weak first derivatives on each finite triangle. The solution is supported in $0\le x\le t$ at time $t\ge0$. The radial reconstruction divides by $r\Omega$, which is uniformly positive on the exterior and has bounded local derivatives; hence the physical field has finite radial energy integrals of squares of the first derivatives and the field itself, with smooth bounded metric and mass coefficients on the support. This is a finite-energy classical boundary excitation, not an ideal delta source. Causality makes the later taper irrelevant to the record through $2L$.

\subsection{Deterministic error and theorem}
Let $Y_j=F(q_j)+e_j$, where $\norm{e_j}_{L^\infty[0,2L]}\le\delta$ for both $j$ (equivalently use bounded pointwise errors with the sup norm). The pair norm is the maximum of the component norms. The inference target is $\Omega|_T$; the estimator is any deterministic map from the pair of records to a candidate target function. There is no assumed sampling grid or computational restriction. Write
\begin{equation}
 \mathcal E(\delta,\Delta)=
 \inf_{\widehat\Omega}\;
 \sup_{(\Omega,V)\ \mathrm{admissible}}\;
 \sup_{\max_j\norm{e_j}_\infty\le\delta}
 \norm{\widehat\Omega(Y_0,Y_1)-\Omega}_{L^\infty(T)} .
\label{eq:risk}
\end{equation}
For a continuous target use its supremum norm, including the open interval contained in $T$.

\begin{theorem}[Joint deterministic minimax law]\label{thm:main}
Under the fixed contract above, there exist $0<c_*\le C_*<\infty$ depending only on the fixed priors, target, geometry, calibration and mass range but not on $\delta$ or $\Delta$ such that
\begin{equation}
 c_*\min\{1,\sqrt{\delta/\Delta}\}
 \le \mathcal E(\delta,\Delta)
 \le C_*\min\{1,\sqrt{\delta/\Delta}\},
 \qquad \delta\ge0,\quad 0<\Delta\le\Delta_0 .
\label{eq:rate}
\end{equation}
The upper bound holds without the slack assumption. At zero noise and every positive gap, the two continuous traces determine $\Omega$ and $V$ uniquely throughout the shell. With one species (or a zero gap), the slack assumption permits distinct admissible conformal factors with identical exact records.
\end{theorem}
The scale in \eqref{eq:rate} is written with fixed dimensional factors absorbed; Section~\ref{sec:meaning} spells out a dimensionless calibration. Uniformity is over arbitrary joint paths, not successive limits.

\section{Exact ramp stability for a single reduced potential}\label{sec:kernel}
Here the potential can be any real $C^2$ function with fixed bound on $[0,L]$ and a regular bounded continuation beyond it. In particular, the argument works with a nonzero constant exterior and does not assume that a potential or its difference is small. For $h$ define the signed anchored double primitive
\begin{equation}
 (\Ptwo h)(y)=\int_0^y(y-x)h(x)\,\dd x,\qquad 0\le y\le L.
\label{eq:primitive}
\end{equation}

\begin{lemma}[Nonlinear ramp norm equivalence]\label{lem:equiv}
For real potentials $p,q$ with $\norm{p}_{C^2},\norm{q}_{C^2}\le Q$ on $[0,L]$, the map \eqref{eq:F} satisfies
\begin{equation}
 c\norm{\Ptwo(q-p)}_{C[0,L]}\le
 \norm{F(q)-F(p)}_{C[0,2L]}\le
 C\norm{\Ptwo(q-p)}_{C[0,L]},
\label{eq:equiv}
\end{equation}
where $c,C>0$ depend only on $Q,L$. The estimate concerns the signed primitive, not the primitive of the absolute potential difference and not an unspecified Sobolev norm.
\end{lemma}

\subsection{Wavefront distribution and the closed Goursat triangle}
Use a causal distributional kernel
\begin{equation}
 G_q(x,t)=\D(t-x)+\mathbf 1_{t\ge x} A_q(x,t)
\label{eq:G}
\end{equation}
with $\D$ the Dirac distribution, distinct from $\delta$ in \eqref{eq:risk}. The tail is constructed, not assumed measured. For $x>0$ differentiation of the Heaviside factor gives
\begin{align*}
 (\partial_t^2-\partial_x^2)(\mathbf 1_{t\ge x}A)
 &=\mathbf 1_{t\ge x}(A_{tt}-A_{xx})\\
 &\quad+2\D(t-x)(A_t+A_x)(x,x).
\end{align*}
The terms in $\D'$ cancel since the front is characteristic. The wave part on $\D(t-x)$ vanishes, whereas multiplication by $q$ contributes $q(x)\D(t-x)$. Hence the tail must satisfy
\begin{equation}
 A_{tt}-A_{xx}+q(x)A=0,\qquad
 A(0,t)=0,\qquad A(x,x)=-\frac12\int_0^x q(z)\,\dd z .
\label{eq:tail}
\end{equation}
Indeed the front coefficient is $q(x)+2\frac{\dd}{\dd x} A(x,x)$ and vanishes with this datum and $A(0,0)=0$. This is also the boundary normalization $G_q(0,t)=\D(t)$.

Introduce characteristic coordinates $u=(t+x)/2$, $v=(t-x)/2$ and $K(u,v)=A(u-v,u+v)$. The relevant closed triangle is $0\le v\le u\le L$. Let $a(u)=-\tfrac12\int_0^u q(z)\,\dd z$. Then
\[
 K_{uv}=-q(u-v)K,\qquad K(u,0)=a(u),\qquad K(v,v)=0.
\]
Integration over $[v,u]\times[0,v]$ gives the exact equation
\begin{equation}
 K(u,v)=a(u)-a(v)-\int_v^u\int_0^v
 q(\alpha-\beta)K(\alpha,\beta)\,\dd\beta\,\dd\alpha .
\label{eq:volterra}
\end{equation}
The iterated integral operator is supported on ordered subdomains in each coordinate. Enlarging these to ordered rectangles gives the bound
$Q^n u^n v^n/(n!)^2$ times the sup norm of the input for its $n$th iterate. Consequently the Neumann series converges uniformly absolutely and gives a continuous solution with a uniform bound. Applying the same iterate estimate to the homogeneous equation proves uniqueness.

The required closed-triangle $C^2$ control follows directly. Differentiating \eqref{eq:volterra} once gives
\begin{align}
 K_u&=a'(u)-\int_0^v q(u-\beta)K(u,\beta)\,\dd\beta,\label{eq:Ku}\\
 K_v&=-a'(v)+\int_0^v q(v-\beta)K(v,\beta)\,\dd\beta
 -\int_v^u q(\alpha-v)K(\alpha,v)\,\dd\alpha .\label{eq:Kv}
\end{align}
First derivatives are continuous and uniformly bounded. For the second derivatives,
\begin{align}
 K_{uu}&=a''(u)-\int_0^v
 [q'(u-\beta)K(u,\beta)+q(u-\beta)K_u(u,\beta)]\,\dd\beta,\\
 K_{uv}&=-q(u-v)K(u,v),\\
 K_{vv}&=-a''(v)+2q(0)K(v,v)\notag\\
 &\quad+\int_0^v[q'(v-\beta)K(v,\beta)+q(v-\beta)K_u(v,\beta)]\,\dd\beta\notag\\
 &\quad+\int_v^u[q'(\alpha-v)K(\alpha,v)-q(\alpha-v)K_v(\alpha,v)]\,\dd\alpha .
\label{eq:Kvv}
\end{align}
All the right sides extend continuously to the edges and are uniformly bounded in $Q,L$. Here $2q(0)K(v,v)=0$ is the moving-limit contribution. On $v=0$, $K_u=a'$ and $K_{uu}=a''$. On $u=v$, $K_u+K_v=0$, $K_{uv}=0$, and $K_{uu}+K_{vv}=0$ by the displayed formulas, consistent with twice differentiating the zero boundary datum. At $(0,0)$ the first derivatives are $(a'(0),-a'(0))$ and the second derivatives in order $(uu,uv,vv)$ are $(a''(0),0,-a''(0))$. Thus there is no requirement $q(0)=0$. These are continuous extensions of interior derivatives with one-sided values at the boundary. They supply the uniform $C^2$ bounds of $A$ on $0\le x\le t$, $(t+x)/2\le L$ by the affine coordinate change. The same construction on larger finite triangles is available for the auxiliary distributions; no later measurement is used.

Convolution in time with the actual ramp gives
\begin{equation}
 w(x,t)=f(t-x)+\int_x^t A_q(x,\tau)f(t-\tau)\,\dd\tau
 \quad(t\ge x),\label{eq:w}
\end{equation}
and zero for $t<x$. It satisfies the reduced wave equation distributionally, the boundary datum, and zero past. Uniqueness of this outgoing finite-energy solution follows from the energy inequality for the homogeneous-boundary difference: on a finite causal domain add a fixed positive multiple of $w^2$ to the energy to handle bounded real $q$, bound its derivative by the energy, and use zero initial energy and Gronwall. Formula \eqref{eq:w} also verifies the finite-energy assertion in Section~\ref{sec:model}. In particular
\[
 \partial_xG_q=-\D'(t-x)-\D(t-x)A_q(x,x)+\mathbf 1_{t\ge x}A_{q,x}(x,t).
\]
At $x=0$, $A_q(0,0)=0$, so the direct term is $-f'$ and on the observed interval
\begin{equation}
 F(q)(t)=\int_0^t A_{q,x}(0,\tau)(t-\tau)\,\dd\tau .
\label{eq:trace}
\end{equation}
This is continuous and vanishes at time zero, including on constant positive backgrounds.

\subsection{An exact causal convolution Wronskian}
Put $h=q-p$, and write $*$ for time convolution of causal distributions. For each spatial parameter $x$ define
\begin{equation}
 W(x)=(\partial_xG_q)*G_p-G_q*(\partial_xG_p).
\end{equation}
The supports of each kernel and its spatial derivatives lie in $[x,\infty)$ in time. Their convolution is well-defined locally in time and derivatives commute with convolution. In particular, both mixed terms cancel upon differentiating $W$; the distributional equations $G_{q,xx}=G_{q,tt}+qG_q$ and the analogue for $p$ yield
\begin{align}
 W_x&=(G_{q,tt}+qG_q)*G_p-G_q*(G_{p,tt}+pG_p)\notag\\
 &=h(x)G_q*G_p.\label{eq:Wr}
\end{align}
All moving-wavefront derivatives are included in this identity. The product rule may be read after pairing with compactly supported time test functions, so it is not a manipulation of pointwise delta products. At the calibrated boundary $W(0)=\partial_xG_q(0)-\partial_xG_p(0)$, because both boundary kernels are $\D$. Its convolution with $f$ is the ramp trace difference. At any fixed $X>L$, both $W(X)$ and $W_x(X)$ have support in $t\ge2X$; their convolutions with causal $f$ vanish on a neighborhood of the entire observation interval including $2L$. Integrating \eqref{eq:Wr} to $X$, then convolving with $f$, thus gives the exact identity
\begin{equation}
 F(q)(t)-F(p)(t)=-\int_0^{t/2}h(x)(G_q*G_p*f)(x,t)\,\dd x,
 \qquad 0\le t\le 2L .
\label{eq:identity}
\end{equation}
There is no infinity boundary condition for $W$, no late-time decay assumption, and no half-weight or residual endpoint term at the last observed time. The convolutions with the continuous causal ramp make the integrand an ordinary continuous function on the causal triangle (the delta--delta term is $f(t-2x)$). This justifies the integral through both endpoints by continuity. The identity uses both full nonlinear kernels; it is not a first variation.

\subsection{Ramp rescaling and the negative-norm estimate}
Take $t=2y$ and write $s=2(y-x)\ge0$. In \eqref{eq:identity}, decompose the two kernels into delta and tail. The result is
\begin{equation}
 (G_q*G_p*f)(x,2y)=s+E(y,x),
\end{equation}
where, exactly,
\begin{align}
 E(y,x)&=\int_0^s(s-z)[A_q(x,x+z)+A_p(x,x+z)]\,\dd z\notag\\
 &\quad+\int_{\substack{z,z'\ge0\\z+z'\le s}}
 (s-z-z')A_q(x,x+z)A_p(x,x+z')\,\dd z\,\dd z'.
\label{eq:E}
\end{align}
The leading $s$ comes from the two deltas; the first integral is the two delta--tail terms and the second is the tail--tail term. Every tail already contains all scattering orders. Substitution $z=s\theta$, $z'=s\theta'$ gives $E=s^2 U+s^3 Z$ with
\begin{align*}
 U(y,x)&=\int_0^1(1-\theta)
 [A_q(x,x+s\theta)+A_p(x,x+s\theta)]\,\dd\theta,\\
 Z(y,x)&=\int_{\substack{\theta,\theta'\ge0\\\theta+\theta'\le1}}
 (1-\theta-\theta')A_q(x,x+s\theta)A_p(x,x+s\theta')
 \,\dd\theta\,\dd\theta'.
\end{align*}
The arguments in characteristic coordinates are $u=x+(y-x)\theta\le y\le L$ and $v=(y-x)\theta$; they are affine in $x$ at fixed $y$, with uniformly bounded derivatives. The preceding closed-triangle bounds therefore give bounded $U,Z$ and bounded first and second $x$ derivatives on $0\le x\le y\le L$. In particular,
\begin{equation}
 E(y,y)=0,\qquad E_x(y,y)=0,\qquad |E_{xx}(y,x)|\le M(Q,L).
\label{eq:vanish}
\end{equation}
This bound is for the full nonlinear remainder kernel, not an approximation by a small potential.

Let $H=\Ptwo h$ so that $H''=h$ and $H(0)=H'(0)=0$. The leading term in the Wronskian integral is $-2H(y)$, and for the remaining term two integrations by parts give
\begin{equation}
 \int_0^y H'' E\,\dd x
 =[H'E-HE_x]_0^y+\int_0^y H E_{xx}\,\dd x .
\end{equation}
Both boundary terms vanish separately: the anchored values at zero vanish, and \eqref{eq:vanish} holds at the upper diagonal. Consequently with $D(y)=F(q)(2y)-F(p)(2y)$,
\begin{equation}
 D(y)=-2H(y)-\int_0^y H(x)E_{xx}(y,x)\,\dd x .
\label{eq:negative}
\end{equation}
The sup upper bound is $(2+ML)\norm{H}_\infty$. Conversely
\[
 |H(y)|\le\tfrac12\norm{D}_\infty+\tfrac M2\int_0^y|H(x)|\,\dd x ,
\]
so Gronwall gives $\norm{H}_\infty\le\tfrac12e^{ML/2}\norm{D}_\infty$. This proves Lemma~\ref{lem:equiv}, with $c=2e^{-ML/2}$ and $C=2+ML$. It requires neither differentiation of noisy data nor a residual bound in an unsigned norm of $h$.

\section{Independent analytic normalization diagnostic}\label{sec:diagnostic}
A nonzero constant background tests the sign, round-trip factor and nonlinear Wronskian. Consider $q(x)=m>0$ on the whole half-line. Here $m$ is a constant reduced mass-squared potential, not a particle rest mass. For the calculation use an untapered causal ramp, giving the identical finite record before tapering. With Laplace variable $\zeta>0$, the decaying solution is
\[
 \widehat w_m(x,\zeta)=\frac{e^{-x\sqrt{\zeta^2+m}}}{\zeta^2},\qquad
 \widehat F_m(\zeta)=\frac{\zeta-\sqrt{\zeta^2+m}}{\zeta^2}.
\]
The binomial expansion and Laplace inversion give
\begin{align}
 F_m(t)&=-\sum_{k=1}^\infty \binom{1/2}{k}\frac{m^k t^{2k}}{(2k)!}\notag\\
 &=-\frac{mt^2}{4}+\frac{m^2t^4}{192}-\frac{m^3t^6}{11520}+\cdots .
\label{eq:constant}
\end{align}
The time series is entire, and termwise Laplace transformation is absolutely convergent for $\zeta>\sqrt m$, so Laplace uniqueness proves the exact formula for causal $t\ge0$. For a second positive constant $n$ the transform of the right side of \eqref{eq:identity}, extended to all times for the untapered ramps, is independently
\begin{equation}
 -(m-n)\int_0^\infty
 \frac{e^{-x(\sqrt{\zeta^2+m}+\sqrt{\zeta^2+n})}}{\zeta^2}\,\dd x
 =-\frac{m-n}{\zeta^2(\sqrt{\zeta^2+m}+\sqrt{\zeta^2+n})}.
\end{equation}
Rationalization gives precisely $\widehat F_m-\widehat F_n$. At $t=2y$ the leading difference is $-(m-n)y^2=-2H(y)$, while the higher terms are nonzero for distinct positive constants. This verifies the normalization beyond the free-background first variation. It tests the universal reduced-potential lemma, not an admissible two-world pair at one mass with equal physical collars.

\section{Proof of the upper minimax bound}\label{sec:upper}
For two worlds feasible for the same pair of observations, let their reduced potentials be $q_j,\widetilde q_j$ and conformal squares $b,\widetilde b$. Trace differences have norm at most $2\delta$ in each species. By the lower inequality of \eqref{eq:equiv},
\[
 \norm{\Ptwo(q_j-\widetilde q_j)}_\infty\le 2\delta/c,\qquad j=0,1.
\]
Subtract the two mass equations \eqref{eq:gap} across worlds and use linearity of the primitive:
\begin{equation}
 \norm{\Ptwo(b-\widetilde b)}_\infty\le\frac{4\delta}{c\Delta}.
\label{eq:cancel}
\end{equation}
Division by the small gap has occurred at the primitive level. First reconstructing each $q_j$ in sup norm and then dividing by $\Delta$ would not give the sharp joint exponent.

For clarity, let $g=b-\widetilde b$, $J=\Ptwo g$, $S=\norm{J}_\infty$, and let $N$ be a uniform cap on $\norm{g''}_\infty$. By the fixed collars, $g=0$ near either boundary. At points outside the collars choose $0<\ell\le\ell_0$ for a fixed $\ell_0>0$ that keeps both shifted points in $[0,L]$. The exact symmetric second difference is
\begin{equation}
 \frac{J(x+\ell)-2J(x)+J(x-\ell)}{\ell^2}
 =\frac1{\ell^2}\int_{-\ell}^{\ell}(\ell-|z|)g(x+z)\,\dd z.
\end{equation}
The weight integrates to one after normalization and has normalized second moment $\ell^2/6$. Symmetric Taylor expansion with remainder bounded by $N z^2/2$ gives
\begin{equation}
 |g(x)|\le 4S/\ell^2+N\ell^2/12.
\end{equation}
For small $S>0$ choose $\ell$ proportional to $S^{1/4}$ within $\ell_0$, obtaining $\norm{g}_\infty\le C_I\sqrt S$. If $S=0$, $J=0$ implies $g=0$. For larger $S$ the fixed sup cap gives a constant bound, hence $\norm{g}_\infty\le C'_I\min(1,\sqrt S)$ with an adjusted fixed constant. Since $b,\widetilde b$ are bounded below away from zero, the exact relation
\[
 \Omega-\widetilde\Omega=\frac{b-\widetilde b}{\sqrt b+\sqrt{\widetilde b}}
\]
and \eqref{eq:cancel} bound the feasible diameter on the whole shell by $C_U\min(1,\sqrt{\delta/\Delta})$. On actual data at least one feasible world exists. Selecting any feasible world gives a deterministic estimator with this worst-case error; on off-model empty feasible sets its output can be arbitrary. This existence argument is not a claim of computational reconstruction or stochastic measurability.

At $\delta=0$ the same analysis gives uniqueness of $b$; in fact Lemma~\ref{lem:equiv} implies equality of each $q_j$ by vanishing second primitives. For $\Delta>0$, $b=(q_1-q_0)/\Delta$ and $V=q_0/b-\mu_0$ give exact recovery of both physical functions on $[0,L]$.

\section{Matching lower bound by physical compensation}
Choose a fixed open interval $I$ strictly in the free part of $T$, and a smooth real compactly supported bump $\chi$ in $I$ equal to one near $x_*\in I$. Set, for $0<\ell\le\ell_*$ with $\ell_*$ fixed sufficiently small,
\begin{equation}
 J_\ell(x)=a\ell^4\chi(x)\cos((x-x_*)/\ell),\qquad
 g_\ell=J_\ell'' .
\label{eq:osc}
\end{equation}
Here $a>0$ will be fixed small independently of noise and gap; lengths may be expressed in a fixed unit so that $\ell_*\le1$. Both $J_\ell,J_\ell'$ vanish near the shell endpoints. Thus $\Ptwo g_\ell=J_\ell$ exactly, and the zeroth and first moments of $g_\ell$ vanish. Leibniz' rule gives
\begin{equation}
 \norm{J_\ell}_\infty\le a\norm{\chi}_\infty\ell^4,\qquad
 \norm{g_\ell^{(k)}}_\infty\le C_\chi a\ell^{2-k}\ (k=0,1,2),\qquad
 g_\ell(x_*)=-a\ell^2 .
\label{eq:osc-bound}
\end{equation}
Each derivative of the cosine costs one power of $\ell^{-1}$. The oscillation frequency can diverge while the $C^2$ cap remains fixed; no higher-derivative bound is imposed.

Construct two physical worlds
\begin{align}
 \mathrm{A}:&\quad b_A=1,\quad \Omega_A=1,\quad V_A=0,\\
 \mathrm{B}:&\quad b_B=1+g_\ell,\quad \Omega_B=\sqrt{b_B},\quad
 V_B=\frac{\mu_0}{b_B}-\mu_0 .
\label{eq:worlds}
\end{align}
Take $a$ sufficiently small once so that $b_B\ge1/2$ and the chain rule bounds the $C^2$ deviations of $\Omega_B,V_B$ by fixed multiples of $a$ within the prescribed slack. The perturbation supports preserve all collars and the exterior. Also $\mu_0+V_B=\mu_0/b_B>0$ and $\mu_1+V_B=\mu_0/b_B+\Delta>0$. The pair satisfies the same prior and the same measurement calibration. If slack is instead at a smooth admissible base, use $b_B=b_A+g_\ell$ and $\mu_0+V_B=(b_A/b_B)(\mu_0+V_A)$; the same local support, positivity, and $C^2$ estimates hold for sufficiently small $a$. Importantly, each world uses one common $V$ for both masses, not a separately adjusted nuisance for each species.

For the flat base the reduced potentials are
\begin{equation}
 q_{0,A}=q_{0,B}=\mu_0,\qquad
 q_{1,A}=\mu_0+\Delta,\qquad
 q_{1,B}=\mu_0+\Delta(1+g_\ell).
\end{equation}
In the general-base case $q_{0,B}=q_{0,A}$ and $q_{1,B}-q_{1,A}=\Delta g_\ell$ just as here. The first exact physical trace coincides, and the upper half of Lemma~\ref{lem:equiv} gives
\begin{equation}
 \norm{F(q_{1,B})-F(q_{1,A})}_\infty
 \le C\Delta\norm{J_\ell}_\infty
 \le K\Delta\ell^4,
 \qquad K=C a\norm{\chi}_\infty .
\label{eq:lowtrace}
\end{equation}
This is an all-orders trace bound. In particular, a remainder of order $\norm{g_\ell}_\infty^2$ independent of $\Delta$ would be insufficient on arbitrary joint paths, and no such term is left unaccounted for.

At $x_*$, square-root subtraction gives a conformal separation at least $c_0a\ell^2$ using the fixed upper cap on $b$. For $\delta>0$ choose
\begin{equation}
 \ell=\min\left\{\ell_*,\left(\frac{2\delta}{K\Delta}\right)^{1/4}\right\}.
\end{equation}
Then the two exact trace pairs differ by at most $2\delta$ in max norm, so their midpoint is an admissible observation in both worlds. The triangle inequality forces every deterministic estimator at that observation to incur at least half their conformal separation in one world. Since
\[
 \ell^2=\min\{\ell_*^2,\sqrt{2/K}\sqrt{\delta/\Delta}\}
 \ge \min\{\ell_*^2,\sqrt{2/K}\}\min\{1,\sqrt{\delta/\Delta}\},
\]
this yields the lower half of \eqref{eq:rate} uniformly. At $\delta=0$ the lower bound is zero and the upper proves exact recovery. At $\Delta=0$ or for a single mass $\mu_0$, fixing any positive $\ell$ makes the two reduced potentials and therefore records coincide exactly, with distinct conformal factors. For another fixed single mass the identical construction uses that mass in \eqref{eq:worlds}. This proves Theorem~\ref{thm:main}.

\section{Sharp deterministic finite-tag recovery}\label{sec:finite}
We now change only the record contract, not the geometry, drive, prior or
calibration of Section~\ref{sec:model}. For each species $j=0,1$, select
a deterministic list $\mathcal T_j=(t_{j,i})_{i=1}^{m_j}$,
$0\le m_j\le n$, with $t_{j,i}\in[0,2L]$, before observing any data.
The lists may depend on $n,\delta,\Delta$ and the known prior but not on
the world or on earlier readings. The observations are
\[
 Y_{j,i}=F(q_j)(t_{j,i})+e_{j,i},\qquad |e_{j,i}|\le\delta.
\]
These are scalar values of the same calibrated ramp trace \eqref{eq:F},
not impulse responses or estimates of time derivatives.
Define
\begin{equation}
 \mathcal E_n(\delta,\Delta)=
 \inf_{\mathcal T_0,\mathcal T_1,\widehat\Omega}
 \sup_{(\Omega,V)\ \mathrm{admissible}}
 \sup_{|e_{j,i}|\le\delta}
 \norm{\widehat\Omega(Y)-\Omega}_{L^\infty(T)}.
 \label{eq:finite-risk}
\end{equation}
The infimum includes all deterministic estimators and all such lists;
the budget is per species, hence at most $2n$ scalars altogether.

\begin{theorem}[Sharp finite predetermined tag law]\label{thm:finite}
For $n\ge4$, $\delta\ge0$, and $0<\Delta\le\Delta_0$, under the prior
and target assumptions of Theorem~\ref{thm:main}, there are fixed
$0<c_f\le C_f<\infty$ for which
\begin{equation}
 \begin{split}
 c_f\min\{1,\max(n^{-2},\sqrt{\delta/\Delta})\}
 &\le \mathcal E_n(\delta,\Delta)\\
 &\le C_f\min\{1,\max(n^{-2},\sqrt{\delta/\Delta})\}.
 \end{split}\label{eq:finite-rate}
\end{equation}
The constants are independent of $n,\delta,\Delta$.
The upper bound, which does not require perturbation slack, uses
$n$ equally spaced common times per species. The lower bound holds
even for different lists and includes exact equal-record pairs at
zero noise. In particular, finite predetermined records never give
uniform exact recovery over the slack prior.
\end{theorem}

\subsection{Closed-triangle parameter regularity and trace derivatives}
\begin{lemma}\label{lem:regularity}
On the closed characteristic triangle of Section~\ref{sec:kernel},
the map $q\mapsto K_q$ satisfies
\begin{equation}
 \norm{K_q}_{C^3}\le C,\qquad
 \norm{K_q-K_p}_{C^3}\le C\norm{q-p}_{C^2[0,L]},
 \label{eq:C3}
\end{equation}
uniformly under the fixed $C^2$ cap. Here derivatives are interior
derivatives with continuous one-sided extensions to the boundary.
Moreover
\begin{equation}
 \norm{F(q)-F(p)}_{C^4[0,2L]}\le C\norm{q-p}_{C^2[0,L]}.
 \label{eq:C4}
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal L_q$ be the integral operator in
\eqref{eq:volterra} and $a_q(u)=-\frac12\int_0^u q$.
The inherited iterate bound
$\norm{\mathcal L_q^k}\le Q^kL^{2k}/(k!)^2$ gives a uniform
resolvent bound for $(I+\mathcal L_q)^{-1}$ on the continuous
triangle. Subtracting the two equations yields
\[
 (I+\mathcal L_q)(K_q-K_p)
 =(a_q-a_p)(u)-(a_q-a_p)(v)
 -(\mathcal L_q-\mathcal L_p)K_p.
\]
The last operator has norm at most $L^2\norm{q-p}_\infty$;
thus the difference is bounded in $C^0$ by $C\norm{q-p}_\infty$.

For the derivative induction use $B(u,v)=q(u-v)K_q(u,v)$
(in this proof $B$ is not the conformal square). The first and second
formulas \eqref{eq:Ku}--\eqref{eq:Kvv} read
\begin{align*}
 K_u&=a'(u)-\int_0^v B(u,\beta)\,\dd\beta,\\
 K_v&=-a'(v)+\int_0^v B(v,\beta)\,\dd\beta
                  -\int_v^u B(\alpha,v)\,\dd\alpha,\\
 K_{uu}&=a''(u)-\int_0^v B_u(u,\beta)\,\dd\beta,\qquad
 K_{uv}=-B(u,v),\\
 K_{vv}&=-a''(v)+2B(v,v)+\int_0^v B_u(v,\beta)\,\dd\beta
                          -\int_v^u B_v(\alpha,v)\,\dd\alpha.
\end{align*}
Differentiating once more gives
\begin{align*}
 K_{uuu}&=a'''(u)-\int_0^v B_{uu}(u,\beta)\,\dd\beta,\\
 K_{uuv}&=-B_u(u,v),\qquad K_{uvv}=-B_v(u,v),\\
 K_{vvv}&=-a'''(v)+3(B_u+B_v)(v,v)\\
 &\quad+\int_0^v B_{uu}(v,\beta)\,\dd\beta
         -\int_v^u B_{vv}(\alpha,v)\,\dd\alpha .
\end{align*}
In these expressions
\[
 B_u=q'K+qK_u,\quad B_v=-q'K+qK_v,quad a'''=-q''/2,
\]
and
\[
 B_{uu}=q''K+2q'K_u+qK_{uu},\qquad
 B_{vv}=q''K-2q'K_v+qK_{vv}.
\]
All $q$ factors in products are evaluated at $u-v$.
No third derivative of $q$ occurs. The coefficient $3$ in $K_{vvv}$
includes the derivative of the two moving-limit terms $2B(v,v)$
and one endpoint from each integral.

Each differentiation is initially on the open triangle using
continuity at the previous derivative level. Its right side has a
continuous extension to the closure. Tangential differentiation of
a boundary trace follows by taking the limit of the fundamental
theorem of calculus on parallel interior segments, so diagonal
endpoint formulas use only established extensions.
On $v=0$, the pure $u$ derivatives through order three equal
the corresponding derivatives of $a$. On $u=v$, $K_u+K_v=0$,
$K_{uv}=0$, $K_{uu}+K_{vv}=0$; also
$B_u+B_v=q(0)(K_u+K_v)=0$. The third formulas give
$K_{uuv}+K_{uvv}=0$ and $K_{uuu}+K_{vvv}=0$ there, consistent
with the third derivative of the diagonal datum.
At $(0,0)$ the first, second and third derivative tuples, ordered
by decreasing number of $u$ derivatives, are
\[
 (a',-a'),\quad (a'',0,-a''),\quad
 (a''',-q(0)a',q(0)a',-a'''),
\]
where the derivatives of $a$ are evaluated at zero. In particular
nonzero constant collar potentials are compatible with all these
conditions.

Starting with the resolvent bounds, the displayed formulas bound
successively the derivatives through order three by constants
depending only on $Q,L$. Subtracting each formula for $q,p$ at each
stage bounds its product differences using the established lower-order
bounds and $\norm{q-p}_{C^2}$; integration lengths are at most $L$.
This proves \eqref{eq:C3}. The affine change to $A_q$ preserves
these estimates on $0\le x\le t$, $(t+x)/2\le L$.

The exact physical trace \eqref{eq:trace} integrates the tail twice:
\begin{gather*}
 F(q)(0)=\partial_t F(q)(0)=0,\qquad
 \partial_t^2 F(q)(t)=A_{q,x}(0,t),\\
 \partial_t^3 F(q)(t)=A_{q,xt}(0,t),\qquad
 \partial_t^4 F(q)(t)=A_{q,xtt}(0,t).
\end{gather*}
At the endpoints these are one-sided derivatives of the
direct-term-subtracted trace, not global derivatives through the
physical switch. The known direct wave and calibration remain
\eqref{eq:cal}--\eqref{eq:F}. The estimates for $A_q-A_p$ now give
\eqref{eq:C4}; no noisy data are differentiated.
As a check, $A_{q,x}(0,0)=-q(0)/2$ and
$A_{q,xtt}(0,0)=(q(0)^2-q''(0))/8$ by the corner tuples.
For $q=m$, these reproduce the derivatives of \eqref{eq:constant}.
\end{proof}

\subsection{The pair kernel and the gap-normalized upper bound}
Write $J_{q,p}=E_{xx}$ for the full kernel in
\eqref{eq:negative}. In particular the exact nonlinear identity is
\begin{equation}
 D_{q,p}(y)=-2H(y)-\int_0^y H(x)J_{q,p}(y,x)\,\dd x,
 \qquad H=\Ptwo(q-p).
 \label{eq:pair-again}
\end{equation}
The derivation in Section~\ref{sec:kernel} uses causal time
convolution, the support at a fixed $X>L$, the two delta--tail
terms and the tail--tail term, and both vanishing endpoint terms
in the double integration by parts. We need its uniform parameter
version, not a linearization or a Lipschitz estimate in the signed
primitive norm for the kernel itself.

In the fixed-simplex integrals following \eqref{eq:E},
the arguments $(u,v)=(x+(y-x)\theta,(y-x)\theta)$
have $x$ derivatives $(1-\theta,-\theta)$ and zero second
derivatives. They stay on the closed triangle.
Using \eqref{eq:C3}, the product rule and bounded simplex measures,
$U,Z$ and their first two $x$ derivatives have uniformly bounded
sup norms, and the differences between pairs $(q,p),(q',p')$
of all these quantities are bounded by
$C(\norm{q-q'}_{C^2}+\norm{p-p'}_{C^2})$.
Explicitly,
\[
 J_{q,p}=8U-8sU_x+s^2U_{xx}+24sZ-12s^2Z_x+s^3Z_{xx},
 \qquad s=2(y-x).
\]
Consequently
\begin{equation}
 \norm{J_{q,p}-J_{q',p'}}_\infty
 \le C(\norm{q-q'}_{C^2}+\norm{p-p'}_{C^2}).
 \label{eq:Jlip}
\end{equation}
This also verifies boundedness up to $x=y$.

Consider two worlds A and B fitting the same finite record with
errors at most $\delta$. Set
\begin{align*}
 a&=q_{0,A}-q_{0,B},& g&=b_A-b_B,\\
 q_{1,A}-q_{1,B}&=a+\Delta g,& H_a&=\Ptwo a,\quad H_g=\Ptwo g,\\
 D_j(y)&=F(q_{j,A})(2y)-F(q_{j,B})(2y),&
 J_j&=J_{q_{j,A},q_{j,B}}.
\end{align*}
Within each world W, \eqref{eq:gap} gives
$\norm{q_{1,W}-q_{0,W}}_{C^2}\le C\Delta$. Hence
\eqref{eq:C4}, \eqref{eq:Jlip} (and the fixed change $t=2y$) give
\begin{equation}
 \norm{D_0}_{C^4}\le C,\qquad
 \norm{D_1-D_0}_{C^4}\le C\Delta,\qquad
 \norm{J_1-J_0}_\infty\le C\Delta .
 \label{eq:gapregular}
\end{equation}
The middle estimate subtracts the two within-world differences;
it does not follow by dividing arbitrary inter-world trace bounds
by the gap.

Choose $h=L/(n-1)$ and the same tags $t_i=2ih$ for both
species, $i=0,\ldots,n-1$. For any $f_0\in C^4[0,L]$
and $y\in[0,L]$ choose four consecutive grid nodes whose convex
hull contains $y$ (including the endpoint cases).
The cubic Lagrange basis functions have absolute values at most
$27$ there, and the interpolation remainder is at most
$(3h)^4\norm{f_0^{(4)}}_\infty/4!$ by Rolle's theorem.
Thus
\begin{equation}
 \norm{f_0}_\infty\le108\max_i|f_0(ih)|
       +\frac{81}{24}h^4\norm{f_0^{(4)}}_\infty .
 \label{eq:cubic}
\end{equation}
At these common nodes $|D_j|\le2\delta$ and
$|D_1-D_0|\le4\delta$.
Crucially, subtract species \emph{before} cubic interpolation
of the normalized difference: apply \eqref{eq:cubic} to
$D_0$ and $(D_1-D_0)/\Delta$ using \eqref{eq:gapregular}.
This gives
\begin{equation}
 \norm{D_0}_\infty\le C(\delta+h^4),\qquad
 \norm{(D_1-D_0)/\Delta}_\infty\le C(\delta/\Delta+h^4).
 \label{eq:interpgap}
\end{equation}
Interpolating separately using gap-independent absolute error
bounds and then dividing by the gap would lose this uniform rate.
The interpolation is an estimate for feasible clean-record
differences, not a differentiation of noisy values.

Lemma~\ref{lem:equiv} gives $\norm{H_a}_\infty\le C\norm{D_0}_\infty$.
Subtract the two full equations \eqref{eq:pair-again}:
\begin{align}
 \frac{D_1-D_0}{\Delta}(y)
 &=-2H_g(y)-\int_0^y H_g(x)J_1(y,x)\,\dd x\notag\\
 &\quad-\int_0^y H_a(x)\frac{J_1-J_0}{\Delta}(y,x)\,\dd x.
 \label{eq:pairedgap}
\end{align}
The last kernel is uniformly bounded by \eqref{eq:gapregular};
there is no assumption of small inter-world differences.
Using Gronwall exactly as in Lemma~\ref{lem:equiv} and
$\delta\le\Delta_0\delta/\Delta$ we obtain
\begin{equation}
 \norm{H_g}_\infty
 \le C(\norm{(D_1-D_0)/\Delta}_\infty+\norm{H_a}_\infty)
 \le C'(\delta/\Delta+h^4).
 \label{eq:finiteprimitive}
\end{equation}
In particular, the grid remainder carries no inverse gap factor.

The central second difference in Section~\ref{sec:upper} applies
to $g$ with $S=\norm{H_g}_\infty$ and a fixed cap
$N\ge\norm{g''}_\infty$: away from the collars, for uniformly
allowed spans $\ell$, $|g(x)|\le 4S/\ell^2+N\ell^2/12$.
Choosing $\ell$ proportional to $S^{1/4}$ when small, using the
fixed sup cap when large, and $g=0$ in the collars gives
$\norm{g}_\infty\le C\min(1,\sqrt S)$, also valid for $S=0$.
Square-root subtraction with the positive prior yields
\[
 \norm{\Omega_A-\Omega_B}_{L^\infty(T)}
 \le C\min\{1,\sqrt{\delta/\Delta+h^4}\}.
\]
Select any feasible world, or an arbitrary output for an empty
feasible set. Since $h^2\asymp n^{-2}$ for fixed $L$ and $n\ge4$,
this proves the upper bound of Theorem~\ref{thm:finite}.

\subsection{Exact aliases for every predetermined finite menu}
Fix any two legal lists, even if distinct or repeated.
Choose an interval of length $d>0$ compactly contained in the
free target interval. Divide it into $n+1$ equal cells with centers
$x_k$ and let $\ell=d/[4(n+1)]$. Take a nonnegative real smooth
bump $\phi$ supported in $(-1,1)$, with $\phi(0)=\max\phi=1$.
The closures of the $n+1$ scaled supports are disjoint.
For $\alpha$ in the boundary of the cube $[-1,1]^{n+1}$ put
\[
 g_\alpha(x)=a_0\ell^2\sum_{k=1}^{n+1}
            \alpha_k\phi((x-x_k)/\ell).
\]
Here $a_0>0$ is fixed sufficiently small, independently of
$n,\delta,\Delta$ and the menu. Disjoint supports give
$\norm{g_\alpha}_\infty=a_0\ell^2$ (attained in $T$),
$\norm{g_\alpha'}_\infty\le a_0\ell\norm{\phi'}_\infty$,
and $\norm{g_\alpha''}_\infty\le a_0\norm{\phi''}_\infty$.

For flat slack form the genuine physical worlds
\begin{equation}
 b_\alpha=1+g_\alpha,\qquad
 \Omega_\alpha=\sqrt{b_\alpha},\qquad
 V_\alpha=\frac{\mu_0}{b_\alpha}-\mu_0 .
 \label{eq:finite-worlds}
\end{equation}
The chain rule gives uniform $C^2$ deviations of order $a_0$;
positivity and both collars hold, with
$\mu_0+V_\alpha=\mu_0/b_\alpha$ and
$\mu_1+V_\alpha=\mu_0/b_\alpha+\Delta$.
Thus for every coefficient, including its antipode, the same
unknown nuisance is used in both species and
\[
 q_{0,\alpha}=\mu_0,\qquad
 q_{1,\alpha}=\mu_0+\Delta(1+g_\alpha).
\]
If the slack is at a smooth admissible base $(b_*,V_*)$ instead,
set $b_\alpha=b_*+g_\alpha$ and
$\mu_0+V_\alpha=(b_*/b_\alpha)(\mu_0+V_*)$.
The same support, chain-rule and positivity argument applies,
and $q_{0,\alpha}=q_{0,*}$,
$q_{1,\alpha}=q_{1,*}+\Delta g_\alpha$.

The first species therefore agrees throughout the entire time
interval for all coefficients. Map $\alpha$ to the vector of
second-species values at its prescribed times, padding by zeros
to dimension $n$ if necessary. This map is continuous by
\eqref{eq:C4}, since the potentials depend continuously on
the coefficients. The cube boundary is antipodally homeomorphic
to $S^n$ by $u\mapsto u/\norm{u}_\infty$ with inverse
$\alpha\mapsto\alpha/\norm{\alpha}_2$.
The Borsuk--Ulam theorem \cite{Borsuk} states that any continuous
map $S^n\to\R^n$ identifies some antipodal pair.
Thus some $\alpha,-\alpha$ yield exactly the same second-species
vector, and hence exactly the same complete finite physical record.

At a center with $|\alpha_k|=1$,
\[
 |\Omega_\alpha(x_k)-\Omega_{-\alpha}(x_k)|
 =\frac{2a_0\ell^2}{\sqrt{b_\alpha(x_k)}+
                       \sqrt{b_{-\alpha}(x_k)}}\ge c\ell^2 .
\]
The triangle inequality forces worst-world error at least
half this separation at their common exact record, and zero
errors are allowed for every $\delta\ge0$. This proves
$\mathcal E_n\ge c'n^{-2}$ uniformly over the lists and gap.
The pair may depend on the predetermined lists and gap; the
constants do not. No numerical witness or linearized alias
is needed. This quantifier is not a lower bound for menus drawn
by private randomization or chosen adaptively.

\subsection{Noise floor, saturation and sample resolution}
The compensated oscillatory pair in \eqref{eq:osc}--\eqref{eq:lowtrace}
has identical first-species continuous traces, second-species
trace difference at most $K\Delta\ell^4$, and target separation
at least $c a\ell^2$. This includes the general-base variant.
For $\delta>0$ the choice
$\ell=\min\{\ell_*,(2\delta/(K\Delta))^{1/4}\}$
gives clean records within $2\delta$ on the whole continuous
interval, hence also on every predetermined menu. Their midpoint
is an allowed noisy record in both worlds, so every estimator
has error at least $c\min(1,\sqrt{\delta/\Delta})$.
When $\delta/\Delta$ is large, the fixed $\ell_*$ keeps the
separation positive: this is prior-scale saturation. At
$\delta=0$ this lower bound is trivial but the exact tag alias
remains strictly positive.

The two lower constructions need not use the same pair; each
holds for every fixed menu and estimator, with universal
constants for the fixed prior. Taking their maximum and then
the infimum in \eqref{eq:finite-risk} gives the lower half
of \eqref{eq:finite-rate}, since
\[
 \max(n^{-2},\min(1,\sqrt{\delta/\Delta}))
 =\min(1,\max(n^{-2},\sqrt{\delta/\Delta})).
\]
Together with the upper bound this completes the proof of
Theorem~\ref{thm:finite} for arbitrary joint paths.

For sufficiently small target error $\varepsilon$, the rate
implies necessary orders $n\ge c\varepsilon^{-1/2}$ and
$\delta\le C\Delta\varepsilon^2$; conversely
$n\ge C'\varepsilon^{-1/2}$ and
$\delta\le c'\Delta\varepsilon^2$ suffice with suitable fixed
constants. In particular at sufficiently small noise the sharp
per-species sample-count order is $\varepsilon^{-1/2}$,
not $\varepsilon^{-1}$. This is a count of prescribed scalar
tags on a finite ramp, not a count of independent experimental
trials or a statistical noise bound.

\section{Sharp Gaussian risk under a hard total scalar budget}\label{sec:gaussian}
Keep the physical model, finite ramp, calibration, fixed prior and target of
Section~\ref{sec:model}. Change only the observation contract. For an
integer $N\ge1$, a design $\mathcal D=((j_l,t_l))_{l=1}^m$ is a fixed
deterministic list of $m\le N$ scalar species--time pairs,
$j_l\in\{0,1\}$, $t_l\in[0,2L]$. Repetitions are permitted and each
scalar counts once: a measurement of both species at a common time costs
two scalars. The list may depend on known $N,\sigma,\Delta$ and the prior,
but not on the world or observed values. We stipulate independent
standard normal variables $Z_l$ and observations
\begin{equation}
 Y_l=F(q_{j_l})(t_l)+\sigma Z_l,\qquad \sigma\ge0 .
 \label{eq:gaussian-data}
\end{equation}
The noise standard deviation $\sigma$ is known; $\sigma=0$ denotes the
degenerate point-mass law. There is no additional measurement. This is a
statistical model for calibrated scalar trace values, not a model for
a detector or a quantum shot. Define the expected minimax sup loss
\begin{equation}
 \mathcal R_N(\sigma,\Delta)=
 \inf_{\mathcal D,\widehat\Omega}
 \sup_{(\Omega,V)\ \mathrm{admissible}}
 \mathbb E_{\Omega,V}\norm{\widehat\Omega(Y)-\Omega}_{\infty,T}.
 \label{eq:gaussrisk}
\end{equation}
The infimum is over these lists and Borel measurable estimators (for
example, continuous target functions with the sup-norm Borel structure).
The lower bounds apply to any estimator with measurable target losses.
If exactly $N$ scalars are required, append fixed repeats and ignore
them, which does not change the infimum.

\begin{theorem}[Joint hard-budget Gaussian law]\label{thm:gaussian}
Under the assumptions of Theorem~\ref{thm:main}, let
\[
 M=N\Delta^2/\sigma^2\quad(\sigma>0),\qquad M=\infty\quad(\sigma=0),
 \qquad \lambda(M)=\frac{\log(e+M)}{M},\quad \lambda(\infty)=0 .
\]
For all $N\ge1$, $\sigma\ge0$, and $0<\Delta\le\Delta_0$,
\begin{equation}
 \boxed{\displaystyle
 \mathcal R_N(\sigma,\Delta)\asymp
 \min\{1,\max(N^{-2},\lambda(M)^{2/9})\}.}
 \label{eq:gaussrate}
\end{equation}
Here $\asymp$ means upper and lower inequalities with strictly
positive fixed constants depending only on the prior, target,
calibration, geometry and fixed mass range (and on fixed perturbation
slack for the lower bound). Logs are natural. The upper bound requires
only the caps and positivity. The order is uniform on all joint
parameter paths, not just for fixed gap and noise. The lower bound
holds for every fixed deterministic list, including arbitrary repeats
and unequal species allocations. No claim is made at $\Delta=0$ or
for other measurement contracts.
\end{theorem}

\subsection{Clean common-grid diameter}
For reference, write $J_{q,p}=E_{xx}$ and let $B$ be its uniform bound
from \eqref{eq:vanish} (distinct from the information scale $M$).
Equations \eqref{eq:negative} and \eqref{eq:Jlip} yield
\begin{align}
 D_{q,p}(y)&=-2H(y)-\int_0^y H(x)J_{q,p}(y,x)\,\dd x,
 & H&=\Ptwo(q-p),\label{eq:statidentity}\\
 \norm{H}_\infty&\le\tfrac12 e^{BL/2}\norm{D_{q,p}}_\infty.\notag
\end{align}
The full nonlinear kernel is uniformly bounded even when $\Delta$ is
small. For two physical worlds A and B use the notation
$a=q_{0,A}-q_{0,B}$, $g=b_A-b_B$, $H_a=\Ptwo a$,
$H_g=\Ptwo g$ and $D_j=D_{q_{j,A},q_{j,B}}$, with $J_j$ the associated
pair kernel. At $n\ge4$ common nodes $y_i=iL/(n-1)$ (times $2y_i$),
put $d=\max_{j,i}|D_j(y_i)|$. Then
\begin{equation}
 \norm{\Omega_A-\Omega_B}_{\infty,T}
 \le C\min\{1,(d/\Delta+n^{-4})^{1/2}\}.
 \label{eq:statdiameter}
\end{equation}
Indeed, the closed-triangle $C^3$ and trace $C^4$ bounds
\eqref{eq:C3}--\eqref{eq:C4} and the pair Lipschitz bound
\eqref{eq:Jlip} give \eqref{eq:gapregular}, using the
\emph{within-world} $C^2$ differences $\Delta b_W$.
Interpolate $D_0$ and $(D_1-D_0)/\Delta$ with the cubic estimate
\eqref{eq:cubic}. Their sup norms are bounded by $C(d+n^{-4})$
and $C(d/\Delta+n^{-4})$, respectively; in the second bound the
interpolation remainder is independent of the gap.
From \eqref{eq:statidentity} one gets $\norm{H_a}_\infty\le
C(d+n^{-4})$. Subtracting species gives exactly
\[
 (D_1-D_0)/\Delta
 =-2H_g-\int_0^y H_gJ_1-\int_0^y H_a(J_1-J_0)/\Delta ,
\]
where the integrals are in the variable $x$, from zero to $y$;
the last kernel has uniformly bounded norm. Gronwall and
$d\le\Delta_0 d/\Delta$ give
$\norm{H_g}_\infty\le C(d/\Delta+n^{-4})$.
The centered second-difference estimate in Section~\ref{sec:upper}
bounds $|g(x)|$ outside the collars by
$4\norm{H_g}_\infty/\ell^2+\norm{g''}_\infty\ell^2/12$
for uniformly allowed spans $\ell$. Optimizing $\ell$ proportional
to $\norm{H_g}_\infty^{1/4}$ at small norm, using the fixed sup cap
otherwise, and using positivity for square-root subtraction prove
\eqref{eq:statdiameter}. If $H_g=0$ then $g=0$.
This is a diameter for clean physical trace vectors, not an estimator
that differentiates Gaussian noise.

\subsection{Upper bound: integer repeats and a measurable physical fit}
Take $N\ge8$ and $M\ge M_0$ for a sufficiently large fixed $M_0$.
Set
\begin{equation}
 A_M=\lambda(M)^{-1/9},\quad A_\infty=\infty,\qquad
 n=\lfloor\min\{N/2,A_M\}\rfloor,\qquad
 k=\left\lfloor\frac{N}{2n}\right\rfloor .
 \label{eq:statalloc}
\end{equation}
Choose $M_0$ so that $A_M\ge4$ above it. The integers satisfy $n\ge4$,
$k\ge1$, $2nk\le N$ and $k\ge N/(4n)$ (use
$\lfloor x\rfloor\ge x/2$ for $x\ge1$).
At each of these $n$ common times take $k$ scalars for each species
and average. The resulting $2n$ averaged errors are independent
$N(0,\sigma^2/k)$ random variables; write $W$ for their maximum
absolute value.

For a measurable fit, note that the prior is a subspace of the
separable metric space $C^2[0,L]\times C^2[0,L]$ (each $C^2$ embeds
in three copies of $C[0,L]$ via its derivatives). Metric subspaces
of this second-countable space are separable. Fix a countable dense
enumeration of \emph{actual admissible worlds}, repeating entries if
finite. The grid trace map is continuous for the $C^2$ norm by
\eqref{eq:C4} and the physical products. Let $r_i(z)$ be the maximum
coordinate residual of world $i$ from the averaged vector $z$, and
$r_*(z)=\inf_i r_i(z)$. This finite-valued infimum is a 1-Lipschitz
function of $z$ in the max norm. Select the first $i$ with
$r_i(z)<r_*(z)+\tau$, where $\tau=\Delta n^{-4}>0$. Such an index
exists, each index fiber is Borel, and the selected world gives
a countably valued Borel target estimator. This does not require
compactness, attainment of an exact best fit, or an effective algorithm.
Density gives $r_*(z)\le W$ on data from the true world.
The two clean grid vectors of the true and selected worlds differ
by at most $2W+\tau$. Apply \eqref{eq:statdiameter} pointwise:
\[
 \mathbb E\norm{\widehat\Omega-\Omega}_{\infty,T}
 \le C\min\{1,(n^{-4}+\mathbb EW/\Delta)^{1/2}\},
\]
where we used Jensen's inequality for the square root and separately
the uniform cap on the loss.

For independent standard normals $Z_r$ and any $v>0$, summing
exponentials of both signs gives
\[
 \mathbb E\exp(v\max_{r\le2n}|Z_r|)\le4n\exp(v^2/2).
\] Jensen and optimization
at $v=\sqrt{2\log(4n)}$ give
$\mathbb EW\le\sigma k^{-1/2}\sqrt{2\log(4n)}$.
Thus the uniform expected error is at most
\begin{equation}
 C\min\{1, n^{-2}+(n\log(4n)/M)^{1/4}\}.
 \label{eq:statupper}
\end{equation}
For $\sigma=0$, $W=0$ and the noise term vanishes exactly.
Otherwise $n\le A_M$ and $\log(4n)\le C\log(e+M)$ imply
$n^9\log(4n)\le CM$. The noise term in \eqref{eq:statupper} is
therefore at most $Cn^{-2}$, and
$n\ge\frac12\min\{N/2,A_M\}$ gives
$n^{-2}\le C\max\{N^{-2},\lambda(M)^{2/9}\}$.
At zero noise use $n=\lfloor N/2\rfloor$ with the same positive
fitting tolerance.
The exceptional cases $N<8$ or $0<M<M_0$ are covered by a fixed
admissible output of bounded loss: respectively $N^{-2}\ge1/49$
or $\lambda(M)\ge1/M_0$. This completes the upper bound, without
introducing an extraneous logarithm of the total budget when only
a small number of distinct tags is needed.

\subsection{Statistical lower bound: localized physical primitives}
Fix any legal list before constructing alternatives. Choose a closed
interval $I$ of length $d_I>0$ strictly inside the free part of $T$,
and a fixed smooth slack base $(b_*,V_*)$ (the flat base is
$b_*=1,V_*=0$). Given a supported perturbation $g$, define
\begin{equation}
 b_g=b_*+g,\qquad \Omega_g=\sqrt{b_g},\qquad
 V_g=\frac{b_*}{b_g}(\mu_0+V_*)-\mu_0.
 \label{eq:statcomp}
\end{equation}
If the $C^2$ norm of $g$ is sufficiently small, the chain rule for
the square root and reciprocal on an interval bounded away from zero
gives $C^2$ deviations of order $\norm{g}_{C^2}$ and preserves the
fixed positivity and slack, as well as both collars. In each world
both species experience this very same $V_g$. Exactly,
\begin{equation}
 q_{0,g}=q_{0,*},\qquad q_{1,g}=q_{1,*}+\Delta g.
 \label{eq:statcompgap}
\end{equation}

Choose a real $\psi\in C_c^\infty(-1,1)$ with $\psi''(0)\ne0$.
For $0<h\le h_0\le\min(1,d_I/32)$ in fixed length units, place
$K_0=\lfloor d_I/(4h)\rfloor$ windows
$W_i=[x_i-h,x_i+h]$ inside $I$, with centers at distance
$(4i-2)h$ from its left endpoint. The windows are disjoint and
$K_0\ge d_I/(8h)$. Set
\[
 g_i(x)=a h^2\psi''((x-x_i)/h)
\]
with fixed sufficiently small $a>0$. The derivatives of orders
$r=0,1,2$ have norms bounded by
$a h^{2-r}\norm{\psi^{(r+2)}}_\infty$, so all worlds given by
\eqref{eq:statcomp} obey the prior uniformly in $h,\Delta,i$.
At the center $x_i$ all other worlds agree with the base. The
square-root denominator is bounded above, so pairwise target
separations (also from the base) are at least $c_0 h^2$ for fixed
$c_0>0$.

The signed anchored second primitive of the second-species
potential difference is \emph{exactly}
\begin{equation}
 H_i(y)=\Ptwo(\Delta g_i)(y)=\Delta a h^4\psi((y-x_i)/h).
 \label{eq:statcompact}
\end{equation}
The proposed primitive has second derivative $\Delta g_i$ and
vanishing value and derivative at zero; it and its derivative vanish
beyond the window as well. Thus the two signed moments vanish;
$\norm{H_i}_\infty\le C\Delta h^4$ and
$\int_0^L |H_i(x)|\,\dd x\le C\Delta h^5$.
The first-species trace is unchanged. Apply the exact nonlinear
identity \eqref{eq:statidentity} to $p=q_{1,*}$, $q=q_{1,g_i}$.
The second-species trace difference at time $2y$ satisfies
\begin{equation}
 |D_i(y)|\le C\Delta\bigl(h^4\mathbf 1_{W_i}(y)+h^5\bigr).
 \label{eq:stattail}
\end{equation}
It vanishes before the window by causality and is $O(\Delta h^5)$
outside the support. It need not vanish after the window: the
full pair kernel, not a linearization, accounts for all scattering.
A remainder without the factor $\Delta$ would not suffice.

\paragraph{Light windows under arbitrary fixed designs.}
Let $m_i$ count species-1 readings with $t_l/2\in W_i$,
including repetitions. Since the windows are disjoint,
$\sum_i m_i\le N$. Retain the windows with
$m_i\le2N/K_0\le C_I Nh$; their number $K$ is at least
$\lfloor K_0/2\rfloor\ge c_I/h$. This conclusion does not require
balanced species, an empirical design density, or $Nh\ge1$.
For $\sigma>0$ write $P_i$ and $P_*$ for the observation laws of
the alternative and base. Equal covariance $\sigma^2 I_m$ gives the
exact Gaussian relative entropy
\begin{align}
 \mathrm{KL}(P_i\Vert P_*)
 &=\frac1{2\sigma^2}\sum_{l=1}^{m}
          (\mathbb E_iY_l-\mathbb E_*Y_l)^2\notag\\
 &\le C\frac{\Delta^2}{\sigma^2}(m_i h^8+Nh^{10})
 \le C_1 M h^9 .
 \label{eq:statkl}
\end{align}
Here the outside-window term follows from \eqref{eq:stattail};
$h\le1$ and $m_i\le C_I Nh$. Species 0 costs no relative entropy.
The formula also holds for an empty list, with zero sum.

\paragraph{Large information and logarithmic packing.}
Take $h=\gamma\lambda(M)^{1/9}$, with fixed $0<\gamma\le1$
so small that $C_1\gamma^9\le1/160$.
For all $M$ above a fixed large threshold $M_1$ this is at most
$h_0$, and
\[
 \log K\ge\log(c_I/\gamma)+
 \tfrac19[\log M-\log\log(e+M)]\ge\tfrac1{20}\log(e+M).
\]
Increase $M_1$ to ensure $\log K\ge4\log2$. Then each retained
relative entropy in \eqref{eq:statkl} is at most $(\log K)/8$.
With uniform auxiliary index $U$ on these alternatives and mixture
$\overline P=K^{-1}\sum_iP_i$,
\[
 I(U;Y)=K^{-1}\sum_i\mathrm{KL}(P_i\Vert P_*)
               -\mathrm{KL}(\overline P\Vert P_*)
 \le\tfrac18\log K.
\]
The conditional entropy bound of Fano \cite{Fano},
$H(U\mid Y)\le\log2+\Pr(\text{error})\log K$ for any decoder,
gives error probability at least $1-1/8-1/4=5/8$.
Decode a given estimator by the nearest of the $K$ conformal targets
in sup loss with ties by index. These decisions are measurable;
a decoding error implies loss at least $c_0h^2/2$ by pair separation.
The worst expected loss is at least the average loss, hence at least
$5c_0 h^2/16$. This yields $c\lambda(M)^{2/9}$ uniformly for
all fixed lists when $M\ge M_1$. The auxiliary index is only a
proof device, not a random measurement design. No comparison of
$h$ to $1/N$ is required.

\paragraph{Bounded information and zero noise.}
For $0<M<M_1$ choose a single bump of fixed sufficiently small
width $h_s\in(0,h_0]$. Its uniform scalar mean difference is
at most $C\Delta h_s^4$, so
$\mathrm{KL}(P_i\Vert P_*)\le C M_1 h_s^8\le1/8$ by
choosing $h_s$ once. Pinsker's inequality gives total variation at
most $1/4$. The sum of errors of any test between the two laws is
at least $1-\mathrm{TV}$. The nearest-target test from any estimator
therefore gives worst expected loss at least
$c_0h_s^2(1-\mathrm{TV})/4$, a fixed positive constant.
Together these bounds prove the statistical lower
$c\min\{1,\lambda(M)^{2/9}\}$ for positive noise.
At $\sigma=0$ this term is zero by definition; no relative entropy
between unequal degenerate Gaussian laws is used.

\subsection{Finite-menu floor: exact identical laws}
For the same arbitrary list put $N+1$ disjoint bump supports in $I$,
with centers $z_k$ and radii $\ell=d_I/[4(N+1)]\le1$ (shorten
$I$ if needed). For a smooth real bump $\phi$ supported in $(-1,1)$
with $\phi(0)=\norm{\phi}_\infty=1$, let
\[
 g_\alpha(x)=a_0\ell^2\sum_{k=1}^{N+1}
          \alpha_k\phi((x-z_k)/\ell),\qquad
 \alpha\in\partial[-1,1]^{N+1}.
\]
Disjoint supports bound the $C^2$ norm by a fixed multiple of $a_0$,
chosen sufficiently small. Use \eqref{eq:statcomp}, so species 0
is fixed and species 1 varies by $\Delta g_\alpha$ exactly.
Map $\alpha$ to the clean values for all species-1 entries in the
list, padded by zeros to $\R^N$. This is continuous by
\eqref{eq:C4}. The cube boundary is antipodally homeomorphic
to $S^N$ via $u\mapsto u/\norm{u}_\infty$. By Borsuk--Ulam
\cite{Borsuk}, some antipodes $\alpha,-\alpha$ have identical
values. Species 0 is already equal, so the \emph{complete} mean
vectors coincide. At a center with $|\alpha_k|=1$,
\[
 |\Omega_{g_\alpha}(z_k)-\Omega_{g_{-\alpha}}(z_k)|
 =\frac{2a_0\ell^2}{\sqrt{b_*+g_\alpha}(z_k)+
                       \sqrt{b_*-g_\alpha}(z_k)}
 \ge c\ell^2\ge c' N^{-2}.
\]
The two worlds have identical joint observation laws for all
$\sigma\ge0$, including the common point mass at zero noise.
Integrate the triangle inequality under this common law: the larger
expected loss is at least half their separation. This is not a
bounded-noise event of zero Gaussian probability. It proves
$\mathcal R_N\ge c N^{-2}$ independently of gap and noise.
Both lower bounds hold for every fixed menu and estimator with
uniform constants; taking their maximum and then infimizing
completes Theorem~\ref{thm:gaussian}, since $N^{-2}\le1$.

\subsection{Resource regimes and statistical comparison}
For $N$ fixed the floor persists as $\sigma/\Delta\to0$,
including exactly zero noise. If $M$ stays bounded the risk
remains of order one in fixed prior units even for arbitrarily many
scalars. It tends to zero if and only if both $N\to\infty$ and
$M\to\infty$. For large $N$ the two vanishing terms cross when
\begin{equation}
 M/\log(e+M)\asymp N^9,\qquad
 M\asymp N^9\log N,\qquad
 \frac{\sigma^2}{\Delta^2}\asymp\frac1{N^8\log N}.
 \label{eq:statcrossover}
\end{equation}
The logarithm of effective information, rather than an unconditional
$\log N$, is needed for the uniform law. In the statistical regime
the common-grid resolution in \eqref{eq:statalloc} is of order
$(M/\log(e+M))^{1/9}$, until capped by the scalar budget.
For small desired expected loss $\varepsilon$, the necessary
and sufficient orders (with suitable different fixed constants) are
$N\gtrsim\varepsilon^{-1/2}$ and
$M\gtrsim\varepsilon^{-9/2}\log(1/\varepsilon)$, equivalently
\begin{equation}
 N\gtrsim\max\left\{\varepsilon^{-1/2},
 \frac{\sigma^2}{\Delta^2}\varepsilon^{-9/2}
                  \log(1/\varepsilon)\right\}.
 \label{eq:statcost}
\end{equation}
Indeed $\lambda$ decreases strictly and evaluating it at
$C\varepsilon^{-9/2}\log(1/\varepsilon)$ gives a quantity
comparable to $\varepsilon^{9/2}$; the second term is zero
when $\sigma=0$. These are order allocations and expected
losses, not exact constants or a confidence-level cost.

Stone's classical global nonparametric regression theorem
\cite{Stone} gives the logarithmic sup-norm derivative rate with
exponent $(p-m)/(2p+d)$ in its regression setting, with the
formal correspondence $p=4$, $m=2$, $d=1$ giving $2/9$.
The exponent and logarithmic penalty are thus classical.
The present model-specific statement is not obtained by
identifying a general regression class with the physical prior:
the nonlinear shared-potential compensation, compact signed
second primitive, $\Delta h^5$ tails, light-window lower bound
for every predetermined list, and exact finite-menu indistinguishability
are what give the uniform gap and sampling interplay. The
Gaussian maxima, information inequalities and topological theorem
are standard tools. No claim of a new generic statistical
exponent or an exhaustive priority assessment is made.

\section{The adaptive Gaussian statistical logarithm}\label{sec:adaptive}
We now enlarge only the Gaussian query policy space of Section~\ref{sec:gaussian}.
The physical world, prior, shared within-world $V$, ramp, calibration and target
are unchanged. A policy uses a world-independent private seed $U_0$ and
chooses a species--time action $A_l=(j_l,t_l)\in\{0,1\}\times[0,2L]$
measurably from $U_0$ and the earlier data. Repeats and nonmonotone time
choices are permitted. Every query consumes one scalar and produces
\[
 Y_l=F(q_{j_l})(t_l)+\sigma Z_l,\qquad Z_l\sim N(0,1)
\]
with fresh independent innovations, independent also of the seed and world.
Here $\sigma>0$ is known. There is a hard cap of $N$ scalars across both
species on every history, not a bound in expectation. A randomized
action kernel on the standard Borel action space can be realized by a
measurable inverse distribution function after Borel coding, with
independent uniform seeds; all such randomness, including terminal
randomization, can be collected in $U_0$. Thus conditional on the seed
the actions are ordinary measurable functions of the raw past. If the
policy stops before $N$, pad with species-0 time-zero reads, ignored by
the estimator. If a cap is specified almost surely, forcibly stop at $N$;
this leaves the physical risk unchanged. We can work at the exactly-$N$
horizon with no restriction on the original policy.

Define $\mathcal R_{\rm ad}(N,\sigma,\Delta)$ as the infimum of
$\sup_{(\Omega,V)}\mathbb E\norm{\widehat\Omega-\Omega}_{\infty,T}$
over these policies and estimators with measurable target losses; the
expectation includes the seed. Let $M=N\Delta^2/\sigma^2$ and
$\lambda(M)=\log(e+M)/M$ as before.
\begin{theorem}[Adaptive randomized statistical regime]\label{thm:adaptive}
Under the physical assumptions of Theorem~\ref{thm:main}, including
fixed lower-bound slack in an open free target interval, there exist
$c,C,M_0>0$ such that for $N\ge1$, $0<\Delta\le\Delta_0$, $\sigma>0$
and $M\ge M_0$,
\begin{equation}\label{eq:adbracket}
 c\lambda(M)^{2/9}\le\mathcal R_{\rm ad}(N,\sigma,\Delta)
 \le C\min\{1,\max(N^{-2},\lambda(M)^{2/9})\}.
\end{equation}
In particular for each fixed $0<c_{\rm reg}<\infty$, uniformly on
joint paths $M\to\infty$ with
$M/\log(e+M)\le c_{\rm reg} N^9$,
\begin{equation}\label{eq:adrate}
 \boxed{\mathcal R_{\rm ad}(N,\sigma,\Delta)\asymp
       [\log(e+M)/M]^{2/9}.}
\end{equation}
Constants are independent of the policy, $N,\sigma,\Delta$, with the
same fixed-contract dependence as in Theorem~\ref{thm:gaussian};
the matching upper constant in \eqref{eq:adrate} may also depend on
$c_{\rm reg}$. The upper bound requires no perturbation slack.
Neither the exact finite-list alias nor a matching adaptive sampling
floor is asserted here.
\end{theorem}

\subsection{One further derivative of the nonlinear kernel}
The argument needs a spatial Lipschitz bound on the \emph{actual}
pair kernel $J_{q,p}$, not a linearized response. Recall the exact
closed-triangle construction \eqref{eq:volterra}, in which $K_q$
solves $K_{uv}=-q(u-v)K$ with $K(u,0)=a_q(u)$,
$K(v,v)=0$, $a_q(u)=-\frac12\int_0^u q$. The factorial iterate
bound and the derivative bootstrap in Lemma~\ref{lem:regularity}
give uniform closed-triangle $C^3$ control and $C^2$-Lipschitz
dependence on $q$. In particular $a_q'''=-q''/2$ and the
third derivatives of $K$ require at most two derivatives of
$q(u-v)K$; the corner and boundary extensions have already
been proved there. No enlarged potential regularity class is used.

By the finite-$X$ causal convolution Wronskian \eqref{eq:identity},
the exact ramp integrand is $s+E$, with $s=2(y-x)$,
$E=s^2 U+s^3 Z$ as in \eqref{eq:E}. To see the derivative
control explicitly, put $K_q^\alpha=K_q(x+(y-x)\alpha,(y-x)\alpha)$.
Then
\begin{align*}
 U&=\int_0^1(1-\alpha)(K_q^\alpha+K_p^\alpha)\,\dd\alpha,\\
 Z&=\int_{\alpha,\beta\ge0,\ \alpha+\beta\le1}
 (1-\alpha-\beta)K_q^\alpha K_p^\beta\,\dd\alpha\,\dd\beta .
\end{align*}
At fixed $y$ differentiation of $K_q^\alpha$ uses the
constant-coefficient operator $(1-\alpha)\partial_u-\alpha\partial_v$.
All arguments remain in the closed triangle. Up to order three the
product rule under the fixed integral domains gives uniform bounds,
including continuous one-sided endpoint values, for $U,Z$ and their
$x$ derivatives. Pair differences likewise obey the sum of the
$C^2$ potential differences by Lemma~\ref{lem:regularity}.
The vanishing of $E,E_x$ at $x=y$ and of the two anchored initial
values of $H=\Ptwo(q-p)$ at zero justifies double integration by
parts. Thus \eqref{eq:pair-again} holds with
\begin{align*}
 J&=8U-8sU_x+s^2U_{xx}
       +24sZ-12s^2Z_x+s^3Z_{xx},\\
 J_x&=24U_x-12sU_{xx}+s^2U_{xxx}\\
    &\quad-48Z+72sZ_x-18s^2Z_{xx}+s^3Z_{xxx}.
\end{align*}
In particular there are fixed $B_0,B_1$ with
\begin{equation}\label{eq:adJ}
 |J_{q,p}(y,x)|\le B_0,\qquad
 |\partial_x J_{q,p}(y,x)|\le B_1,\qquad 0\le x\le y\le L .
\end{equation}
The pair difference of $J_x$ also has the same $C^2$-Lipschitz bound.
For clarity, at the diagonal the simplex weights give
$U=(a_q+a_p)/2$, $Z=a_q a_p/6$, and
\begin{align*}
 J(y,y)&=4(a_q(y)+a_p(y)),\\
 J_x(y,y)&=8(K_{q,u}+K_{p,u})(y,0)
 -4(K_{q,v}+K_{p,v})(y,0)-8a_q(y)a_p(y).
\end{align*}
At the corner $J_x(0,0)=-6(q(0)+p(0))$. These are fixed-$y$
partial derivatives, not derivatives along the diagonal.
The bound \eqref{eq:adJ} concerns the complete kernel even when
the pair varies with all signs in the following construction.

\subsection{Dense compensated signs and an extra signed moment}
Fix a closed interval $I=[a_I,a_I+d]$ strictly inside the free-slack
target interval. Choose a smooth real cutoff $\chi$ compactly
supported in $(-1,1)$, identically one near zero, and set
$\psi(z)=(z^4\chi(z))''$. Then
$\int\psi(z)\,\dd z=0$ and $\psi''(0)=24$.
For $0<h\le\min(1,d/32)$ in fixed length units choose
\[
 K=\lfloor d/(4h)\rfloor,\qquad x_i=a_I+(4i-2)h,
 \qquad W_i=[x_i-h,x_i+h],\quad 1\le i\le K.
\]
The windows are disjoint, contained in $I$, with
$d/(8h)\le K\le d/(4h)$. For $\theta\in\{-1,1\}^K$ and a
fixed sufficiently small $a>0$, let
\[
 g_\theta(x)=a h^2\sum_{i=1}^K\theta_i\psi''((x-x_i)/h).
\]
For derivative orders $r=0,1,2$ the sup bound is
$a h^{2-r}\norm{\psi^{(r+2)}}_\infty$, without a factor $K$
because of disjoint supports. With a smooth slack base
$b_*=\Omega_*^2,V_*$, use exact compensation
\begin{equation}\label{eq:adcomp}
 b_\theta=b_*+g_\theta,\qquad
 \Omega_\theta=\sqrt{b_\theta},\qquad
 V_\theta=\frac{b_*(\mu_0+V_*)}{b_\theta}-\mu_0 .
\end{equation}
The reciprocal and square-root maps on a fixed positive range
are locally Lipschitz in $C^2$ by the chain and product rules.
The perturbations are supported in $I$ and uniformly small in
$C^2$ by choosing $a$ once. Hence all worlds satisfy positivity,
the caps, slack and collars, uniformly in the mass range.
In each world there is one shared nuisance $V_\theta$ for both
species, constant throughout the experiment. Substitution gives
$q_{0,\theta}=q_{0,*}$ and $q_{1,\theta}=q_{1,*}+\Delta g_\theta$,
exactly. The anchored primitive is
\begin{equation}\label{eq:adprim}
 H_\theta=\Ptwo(\Delta g_\theta)=\sum_{i=1}^K H_i,
 \qquad H_i(x)=\Delta a h^4\theta_i\psi((x-x_i)/h).
\end{equation}
Indeed both initial values vanish and the second derivative is
$\Delta g_\theta$. Each $H_i,H_i'$ vanishes outside $W_i$;
$\norm{H_i}_\infty\le C\Delta h^4$,
$\int_{W_i}|H_i|\le C\Delta h^5$ and, crucially,
$\int_{W_i} H_i=0$. The latter is an extra signed moment:
two integrations by parts show that the bump in $g_\theta$ has
vanishing moments against polynomials through degree two, rather
than just degrees zero and one.

Any two different sign vectors differ by $2ah^2|\psi''(0)|$
in their conformal squares at some center $x_i$. Division by
the sum of the bounded positive square roots gives
\begin{equation}\label{eq:adsep}
 \norm{\Omega_\theta-\Omega_{\theta'}}_{\infty,T}
 \ge c_{\rm sep} h^2\quad(\theta\ne\theta').
\end{equation}
Continuity gives the same essential-sup separation. The family
and window locations are chosen before any queries, independent
of every policy and seed.

Apply \eqref{eq:pair-again} once to the full dense potential
$q_{1,\theta}$ against $q_{1,*}$, with $J_\theta$ the full
pair kernel. For $y\in[0,L]$,
\[
 F(q_{1,\theta})(2y)-F(q_{1,*})(2y)
 =-2H_\theta(y)-\int_0^y H_\theta(x)J_\theta(y,x)\,\dd x .
\]
For every completed window $W_i\subset[0,y]$ the signed integral
is exactly $\int_{W_i}H_i(x)[J_\theta(y,x)-J_\theta(y,x_i)]\,\dd x$.
It is bounded in absolute value by $CB_1\Delta h^6$, by
\eqref{eq:adJ} and the extra moment. At most one window is
partly covered; its integral is bounded by $CB_0\Delta h^5$
without cancellation. Unreached windows contribute zero.
Summing the absolute bounds gives
\begin{equation}\label{eq:adleak}
 \sup_{\theta,y}|F(q_{1,\theta})(2y)-F(q_{1,*})(2y)
             +2H_\theta(y)|
 \le C\Delta(Kh^6+h^5)\le C'\Delta h^5 .
\end{equation}
This does not superpose nonlinear responses from separate worlds.
Every integral uses the same full pair kernel for the given
$\theta$, including scattering from all signs. The leading primitive
is exactly localized, not the completed nonlinear trace tail.
Without the extra mean-zero moment the completed tails would
only be bounded by $O(\Delta h^5)$ each, hence the sum by
$O(\Delta h^4)$, insufficient for the following comparison.

\subsection{Joint adaptive transcript comparison}
Use the uniform independent sign prior $\Theta$ on the fixed
cube, independent of $U_0$ and the innovations. Write
$m_\theta(j,t)=F(q_{j,\theta})(t)$ and
$m_*(j,t)=F(q_{j,*})(t)$. Define an auxiliary, generally
nonphysical, coordinate experiment with means
\[
 \widetilde m_\theta(j,t)=m_*(j,t)
     -2\mathbf 1_{\{j=1\}}H_\theta(t/2)
\]
and the same fresh Gaussian noise. Only one sign is visible in
the leading term at any action. Equation \eqref{eq:adleak}
bounds the mean difference uniformly by $C\Delta h^5$;
species 0 agrees exactly.

Let $P$ and $Q_{\rm id}$ be the joint laws of
$(\Theta,U_0,Y_1,\ldots,Y_N)$ under the physical and auxiliary
experiments with the same policy functions. Relative to the
common prior and seed law times Lebesgue measure on the
observations, both densities are products of positive Gaussian
conditional densities. At a given raw transcript and seed the
action $A_l=A_l(U_0,Y_{<l})$ is evaluated at the same prefix
in both likelihoods; random realized allocations need not agree
across independent draws. Expanding the conditional log-density
ratio cancels the linear innovation term in conditional
expectation under $P$ and gives
\begin{equation}\label{eq:adkl}
 \mathrm{KL}(P\Vert Q_{\rm id})
 =\mathbb E_P\sum_{l=1}^N
 \frac{|m_\Theta(A_l)-\widetilde m_\Theta(A_l)|^2}{2\sigma^2}
 \le CMh^{10}.
\end{equation}
Actions and stopping decisions are functions of the seed and
raw data, including the padding. The estimate applies
without any continuity of the policy. Importantly, the compared
laws include the unknown signs and the entire seed, not just
the observation marginals. Set
\begin{equation}\label{eq:adh}
 h=\gamma[\log(e+M)/M]^{1/9},
\end{equation}
where $\gamma>0$ will be fixed small. By Pinsker's inequality
their total variation distance is at most
$\sqrt{\mathrm{KL}(P\Vert Q_{\rm id})/2}=o(1)$ as $M\to\infty$,
since $Mh^{10}=\gamma^{10}M^{-1/9}[\log(e+M)]^{10/9}\to0$.
This bound is uniform over all policies and positive noises
in the mass range, without requiring small per-reading
normalized signal. For completeness the event form of Pinsker
follows by applying convexity of $z\log z$ on an event and its
complement to lower bound the joint KL by the Bernoulli KL of
the event probabilities $p,q$. As a function of $p$ the latter
has minimum zero at $q$ and second derivative $1/[p(1-p)]\ge4$,
so is at least $2(p-q)^2$, with endpoints by limits.

\subsection{Full-transcript posterior and predictable evidence}
Under $Q_{\rm id}$ let $i_l=i$ if $j_l=1$ and $t_l/2\in W_i$;
otherwise let $i_l=0$. Define $\alpha_l$ to be
$-2\Delta a h^4\psi((t_l/2-x_i)/h)/\sigma$ for $i_l=i>0$
and zero otherwise. After subtracting the base mean put
$X_l=(Y_l-m_*(A_l))/\sigma$. Then
\[
 X_l=\alpha_l\Theta_{i_l}+Z_l,\qquad \Theta_0=0,\qquad
 \sum_l\alpha_l^2\le
 N(2a\norm{\psi}_\infty\Delta h^4/\sigma)^2=:B\le CMh^8.
\]
All coefficients and indices are predictable with respect to
the seed and preceding data. The bound $B$ is deterministic,
regardless of the allocation to individual windows.

Fix the full raw transcript and seed. For every hypothesis
$\theta$ the action at each realized prefix is the same in
the likelihood. For a query of bit $i>0$, the factor
$\exp[-(X_l-\alpha_l\theta_i)^2/2]$ is proportional,
with sign-independent multiplier, to $\exp(\alpha_l X_l\theta_i)$.
For $i=0$ it is independent of the signs. Multiplication with
the product prior and normalization over the cube give exactly
\begin{equation}\label{eq:adposterior}
 Q_{\rm id}(\Theta=\theta\mid U_0,Y)
 =\prod_{i=1}^K\frac{\exp(\theta_i L_i/2)}{2\cosh(L_i/2)},
 \qquad L_i=2\sum_{l:i_l=i}\alpha_l X_l .
\end{equation}
The posterior factorizes \emph{conditional on the full seed and
transcript}, not on the counts alone; the raw observations are
not independent under the unconditional prior. No additional
sign-dependent action or stop factor remains. This calculation
uses raw-data likelihoods rather than treating the data-dependent
residuals as independent coordinates.

Let $S=\sum_i|L_i|$. The smaller posterior bit probability is
$p_i=(1+e^{|L_i|})^{-1}\ge\tfrac12 e^{-|L_i|}$.
For any full-vector decoder its conditional success is at most
the largest point mass in \eqref{eq:adposterior}. Thus
$1-p\le e^{-p}$ and pathwise Jensen give
\begin{equation}\label{eq:adsuccess}
 Q_{\rm id}(\widehat\Theta=\Theta\mid U_0,Y)
 \le \prod_i(1-p_i)
 \le \exp\{-\tfrac K2\exp(-S/K)\}.
\end{equation}

To bound $S$, enlarge the filtration initially by $\Theta,U_0$.
Each innovation in the auxiliary experiment is fresh even
conditional on this past. In this filtration
\[
 L_i=2\Theta_i\sum_{l:i_l=i}\alpha_l^2+2\mathcal M_i,
 \qquad \mathcal M_i=\sum_{l=1}^N\mathbf1_{\{i_l=i\}}\alpha_l Z_l .
\]
The partial sums are square-integrable martingales:
the coefficient is predictable, the innovation has conditional
mean zero and variance one. Expanding the square, the cross-time
terms vanish upon conditioning on the past at the later time;
the diagonal terms equal the expected squared coefficients.
Consequently $\sum_i\mathbb E_{Q_{\rm id}}\mathcal M_i^2
=\mathbb E_{Q_{\rm id}}\sum_l\alpha_l^2\le B$ (zero
coefficients for padding). We do not condition on the eventual
allocation to declare the noise Gaussian, nor replace a hard
cap with an expected budget. Cauchy--Schwarz gives
\begin{equation}\label{eq:adevidence}
 \mathbb E_{Q_{\rm id}} S\le 2B+2\sqrt{KB}
 \le C(Mh^8+\sqrt{KMh^8}).
\end{equation}
Because $K\asymp h^{-1}$,
$\mathbb E S/K\le C_1Mh^9+C_2\sqrt{Mh^9}$.
For \eqref{eq:adh}, $\log K/\log(e+M)\to1/9$.
Take $\gamma$ so that $20 C_1\gamma^9\le1/16$ and
then $M$ sufficiently large that $h$ is admissible,
$\log K\ge\log(e+M)/20$ and
$C_2\sqrt{\gamma^9\log(e+M)}\le\log K/16$.
It follows that $\mathbb E S\le K\log K/8$.
Markov's inequality bounds the event $S>K\log K/2$ by $1/4$.
On the complement \eqref{eq:adsuccess} is at most
$\exp(-\sqrt K/2)$. Thus the unconditional probability of
correct simultaneous recovery is at most
$1/4+\exp(-\sqrt K/2)$ for every policy and decoder.
For large enough $M$ the exponential and the joint total
variation bound are each at most $1/8$. The physical law
therefore satisfies
\begin{equation}\label{eq:adfail}
 P(\widehat\Theta\ne\Theta)\ge1/2 .
\end{equation}
This is a family-wise error bound, not an estimate of mean
Hamming loss. Constant information per coordinate or a
single-alternative light-window argument would not by itself
supply the logarithmic factor.

\subsection{Physical loss and the matching upper}
For any conformal estimator choose its nearest target restriction
among the finite family $\Omega_\theta|_T$, breaking ties in a
fixed order (choose a fixed candidate if all distances are infinite).
This is a measurable decoder since losses to each candidate
are measurable. By \eqref{eq:adsep}, an incorrect sign vector
implies loss at least $c_{\rm sep}h^2/2$ by the triangle
inequality, with infinite loss satisfying the bound automatically.
Equation \eqref{eq:adfail} gives
\[
 \sup_{(\Omega,V)}\mathbb E\norm{\widehat\Omega-\Omega}_{\infty,T}
 \ge\mathbb E_P\norm{\widehat\Omega-\Omega_\Theta}_{\infty,T}
 \ge c_{\rm sep} h^2/4 .
\]
The prior on physical worlds and all constants were fixed without
reference to any chosen policy, seed or history. Taking the
infimum proves the lower bound in \eqref{eq:adbracket} with
$c=c_{\rm sep}\gamma^2/4$. In particular there is no interchange
of worst-world risk with averaging over a randomized design.

The fixed design of Section~\ref{sec:gaussian} is a legal
adaptive policy. Its clean diameter \eqref{eq:statdiameter}
is obtained by interpolating $D_0$ and $(D_1-D_0)/\Delta$
as whole traces, using the uniform $C^4$ bound and the
divided pair-kernel difference \eqref{eq:Jlip}; no gap
loss enters the grid remainder. With $n,k$ as in
\eqref{eq:statalloc} ($n\ge4$, $k\ge1$, $2nk\le N$,
$k\ge N/(4n)$), average $k$ scalars of each species per
common node. The Borel approximate physical fit with
tolerance $\Delta n^{-4}$ has clean discrepancy at most
$2W+\Delta n^{-4}$, where $\mathbb EW\le
\sigma k^{-1/2}\sqrt{2\log(4n)}$. The detailed construction
of this selection and these bounds was proved above.
Jensen and the clean diameter yield \eqref{eq:statupper},
namely $C\min\{1,n^{-2}+(n\log(4n)/M)^{1/4}\}$.
For sufficiently large $N,M$, $n^9\log(4n)\le CM$,
and $n$ is comparable to $\min\{N,\lambda(M)^{-1/9}\}$.
The exceptional small $N$ case is covered by the bounded
prior loss. This proves the upper in \eqref{eq:adbracket}.
In the claimed regime,
$N^{-2}\le c_{\rm reg}^{2/9}\lambda(M)^{2/9}$ and
$M\to\infty$ implies $N\to\infty$. This completes the
proof of Theorem~\ref{thm:adaptive}.

\subsection{Comparison with adaptive sensing and the open floor}
The power $2/9$ and the generic global sup-norm logarithm
are classical (Stone \cite{Stone}); the preceding proof
establishes their persistence under feedback in this physical
nonlinear oracle. The nearest adaptive regression comparison
is Bull \cite{Bull}: its Theorems 5 and 6 give, for the stated
classes, a uniform-grid local sup rate with a logarithm and
an adaptive lower matching the algebraic power; Theorem 8 gives
a logarithmic fixed-design lower for its specified class,
and the paper exploits spatial inhomogeneity to improve rates.
These statements are not a converse with the logarithm for
the present compensated dense derivative experiment.
Castro \cite{Castro}, Theorem 4.1 and Corollary 4.1, studies
adaptive Gaussian coordinate sensing under a precision budget,
with expected support symmetric-difference risk and a sparse
logarithmic signal threshold. This loss is not our
constant-probability simultaneous sign-recovery criterion.
Malloy and Nowak \cite{MalloyNowak}, Section III, give a
logarithmic sequential support-recovery converse with an
expected sampling budget and coordinate-wise decisions (as
defined there). That result is not a black-box converse for
global cross-coordinate feedback with variable predictable
amplitudes and a hard total count.

The model-specific steps are the exact common-nuisance
compensation with an additional signed moment, the full
nonlinear completed-tail cancellation, and the joint-law
comparison to a coordinate experiment in which the
simultaneous-recovery argument is proved directly.
No generic adaptive inference exponent, new multiple-testing
principle, or exhaustive priority claim is made.

The logarithm is of effective information $M$, not necessarily
of $N$. In the statistical regime the small expected-loss
information cost is of order
$\varepsilon^{-9/2}\log(1/\varepsilon)$, with the regime
restriction and fixed constants. The lower in
\eqref{eq:adbracket} holds for large $M$ even outside the
regime, but may then be smaller than the inherited fixed-design
sampling floor $N^{-2}$. Establishing or refuting an analogous
floor for randomized/adaptive policies when sampling dominates,
including at $\sigma=0$, remains open here. The fixed-list
Borsuk--Ulam alias cannot be chosen after seeing a random or
history-dependent list; it does not justify such an extension.
The positive-noise likelihood argument makes no passage to
$\sigma=0$. Nor is there a new claim for other noise processes,
unknown noise, finite noisy recovery of $V$, general spacetime
metrics, or actual detector data.

\section{Fixed causal finite exposure: sharp deterministic geometry recovery}\label{sec:boxcar}

We now change the observation operator, not the physical model of
Section~\ref{sec:model}. In particular the positive exterior mass, the calibrated
collars, the prescribed finite-energy ramp, the shared within-world $V$,
and the target and slack conditions remain exactly as before.
Put $d_q(y)=F(q)(2y)$ for $0\le y\le L$ and extend it by zero for $y<0$.
Fix a known width $0<w\le L$ in the coordinate $y=t/2$ and define
\begin{equation}
 B_w d(y)=\frac1w\int_{y-w}^y d(s)\,\dd s,\qquad 0\le y\le L.
 \label{eq:boxavg}
\end{equation}
Here $w$ denotes the window width, not the reduced field of
\eqref{eq:reduce}. Each reading is one normalized trailing average,
including when part of its window precedes zero; the denominator is
always $w$. The known terms in \eqref{eq:cal}--\eqref{eq:F} are
averaged and added to the physical average, with known zero prehistory.
Neither a point reading nor differentiation of an observed field is
required. Subtracting an additional known same-species reference
$d_{\mu_j}$ is harmless. There is no periodic continuation.

For any positive integer $n$, take at most $n$ predetermined tags
$y_{j,i}\in[0,L]$ per species (possibly different lists and repetitions).
The data are $Y_{j,i}=B_w d_{q_j}(y_{j,i})+e_{j,i}$, with
$|e_{j,i}|\le\delta$. Define $\mathcal R_{n,w}(\delta,\Delta)$ as the
infimum over such deterministic lists and deterministic estimators
of the worst admissible-world, worst-error supremum loss on $T$ for
$\Omega$, as in \eqref{eq:risk}. Define $\mathcal R_{\infty,w}$ for
two continuous averaged records with bounded pointwise error.

\begin{theorem}[Fixed-width causal average law]\label{thm:boxcar}
Under the physical contract of Section~\ref{sec:model}, for each fixed
$w\in(0,L]$ there are constants $0<c_w\le C_w<\infty$ such that
\begin{align}
 \mathcal R_{n,w}(\delta,\Delta)
 &\asymp_w\min\{1,\max(n^{-2},(\delta/\Delta)^{2/5})\},
 \label{eq:boxrate}\\
 \mathcal R_{\infty,w}(\delta,\Delta)
 &\asymp_w\min\{1,(\delta/\Delta)^{2/5}\}.
 \label{eq:boxcontinuous}
\end{align}
The constants are independent of $n\ge1$, $\delta\ge0$ and
$0<\Delta\le\Delta_0$; they may depend on $w$ and all fixed contract
parameters. The upper bounds require no perturbation slack; the lower
bounds require the slack and the free target interval specified before
\eqref{eq:kg}. For each positive gap, exact continuous averages identify
both $\Omega,V$ on the shell, whereas every fixed finite menu has an exact
physical alias separated in $\Omega|_T$ by at least $c_w n^{-2}$.
\end{theorem}
All statements are deterministic and at fixed positive width. The
Gaussian results above concern point readouts only.

\subsection{An exact signed third-primitive identity}

Write $P a(y)=\int_0^y a(x)\,\dd x$ for the anchored primitive;
$P^2$ agrees with \eqref{eq:primitive}. For two arbitrary reduced
potentials $q,p$ with the fixed $C^2$ cap, set $a=q-p$,
$D=d_q-d_p$, $H=P^2a$, $G=P^3a$, and $I=PD$.
The exact causal Wronskian \eqref{eq:identity} gives
$D(y)=-\int_0^y a(x)(s+E(y,x))\,\dd x$ with $s=2(y-x)$.
The front condition \eqref{eq:tail}, the closed characteristic
triangle equation \eqref{eq:volterra} and the ramp convolution
\eqref{eq:trace} are already derived above; this formula involves
both actual potentials, including their full tail--tail convolution.
In particular, its sign comes from the zero causal upper spatial
boundary at $X>L$. Both integration-by-parts endpoint terms vanish
by \eqref{eq:vanish} and the anchored values of $H$. Thus
\begin{equation}
 D(y)=-2H(y)-\int_0^y H(x)J_{q,p}(y,x)\,\dd x,\qquad J=E_{xx}.
 \label{eq:boxdouble}
\end{equation}

For completeness, the derivative control required in passing to a
third primitive is precisely that proved in Lemma~\ref{lem:regularity}
and \eqref{eq:adJ}, which we use here for arbitrary pairs. In the
notation of \eqref{eq:E}, let $K_q^\theta=
K_q(x+(y-x)\theta,(y-x)\theta)$, and write
\begin{align*}
 U&=\int_0^1(1-\theta)(K_q^\theta+K_p^\theta)\,\dd\theta,\\
 Z&=\int_{\theta,\theta'\ge0,\ \theta+\theta'\le1}
 (1-\theta-\theta')K_q^\theta K_p^{\theta'}\,\dd\theta\,\dd\theta'.
\end{align*}
Then $E=s^2U+s^3Z$ exactly. In the closed triangle the factorial
resolvent bound and the moving-endpoint derivative induction in
Lemma~\ref{lem:regularity} give uniform $C^3$ bounds and $C^2$-Lipschitz
dependence of $K_q$. The last induction uses $a_q'''=-q''/2$ and
second derivatives of $q(u-v)K_q(u,v)$, never $q'''$.
Differentiation under each fixed simplex uses the operator
$(1-\theta)\partial_u-\theta\partial_v$ on its tail factor and
the product rule on the two-tail term. With $s_x=-2$ this gives
\begin{align*}
 J&=8U-8sU_x+s^2U_{xx}+24sZ-12s^2Z_x+s^3Z_{xx},\\
 J_x&=24U_x-12sU_{xx}+s^2U_{xxx}-48Z
          +72sZ_x-18s^2Z_{xx}+s^3Z_{xxx}.
\end{align*}
The diagonal values, including the product term, are
\begin{align*}
 J(y,y)&=4(a_q(y)+a_p(y)),\\
 J_x(y,y)&=8(K_{q,u}+K_{p,u})(y,0)
       -4(K_{q,v}+K_{p,v})(y,0)-8a_q(y)a_p(y).
\end{align*}
In particular $J_x(0,0)=-6(q(0)+p(0))$.
Here $J_x$ differentiates the second argument at fixed first argument,
not the diagonal trace. All these derivatives extend continuously
to the closed triangle. In addition to \eqref{eq:adJ}, the
product-difference identity and \eqref{eq:C3} give
\begin{equation}
 \norm{J-J'}_\infty+\norm{J_x-J'_x}_\infty
 \le C(\norm{q-q'}_{C^2}+\norm{p-p'}_{C^2}),
 \label{eq:boxJlip}
\end{equation}
where primes denote a second pair, not derivatives.

Integrate \eqref{eq:boxdouble} in the outer variable and change the
order over the compact triangle:
\[
 I(y)=-2G(y)-\int_0^y G'(x)M(y,x)\,\dd x,
 \qquad M(y,x)=\int_x^y J(z,x)\,\dd z .
\]
At fixed $y$, $M_x=-J(x,x)+\int_x^y J_x(z,x)\,\dd z$.
Integration by parts uses $G(0)=0$ and $M(y,y)=0$, giving
\begin{align}
 I(y)&=-2G(y)-\int_0^y G(x)K_{q,p}^{[3]}(y,x)\,\dd x,\label{eq:boxtriple}\\
 K_{q,p}^{[3]}(y,x)&=J_{q,p}(x,x)-\int_x^y J_{q,p,x}(z,x)\,\dd z .
 \label{eq:boxK}
\end{align}
The minus sign inside the integrated kernel is essential.
The kernel is continuous, including on the diagonal. Set
$B_*=B_0+LB_1$ with the constants of \eqref{eq:adJ}; then
$\norm{K^{[3]}}_\infty\le B_*$ and
\begin{equation}
 \norm{K_{q,p}^{[3]}-K_{q',p'}^{[3]}}_\infty
 \le C(\norm{q-q'}_{C^2}+\norm{p-p'}_{C^2}).
 \label{eq:boxKlip}
\end{equation}
No second spatial derivative of $J$ is needed.
The triangle inequality and Gronwall applied to
$2|G(y)|\le\norm I_\infty+B_*\int_0^y|G(x)|\,\dd x$ yield
\begin{equation}
 2e^{-B_*L/2}\norm{P^3(q-p)}_\infty\le\norm I_\infty
 \le(2+B_*L)\norm{P^3(q-p)}_\infty.
 \label{eq:boxnorm}
\end{equation}
This is a signed anchored third-primitive estimate for the full
nonlinear physical forward map, not a Born approximation.

\subsection{Finite causal sum and the calibrated delayed switch}
For $A=B_wD$ extend $I$ by zero to negative arguments. Exactly,
$wA(y)=I(y)-I(y-w)$, hence
\begin{equation}
 I(y)=w\sum_{k=0}^{\lfloor y/w\rfloor}A(y-kw),\qquad
 \norm I_\infty\le(L+w)\norm A_\infty,\qquad
 \norm A_\infty\le 2\norm I_\infty/w.
 \label{eq:boxtelescope}
\end{equation}
The residual argument is strictly negative, and at an integer
multiple of $w$ the last term is $A(0)=0$. When $w=L$,
$I=wA$ directly. All nonnegative arguments lie in the available
continuous interval. The sum will be applied to feasible continuous
differences after interpolation, not used to prescribe any extra
shifted measurements. Together with \eqref{eq:boxnorm}, this proves
single-species norm equivalence of the averaged trace difference
and the signed third primitive.

Let worlds A and B be admissible and set
\[
 a=q_{0,A}-q_{0,B},\quad g=b_A-b_B,\quad
 q_{1,A}-q_{1,B}=a+\Delta g.
\]
Use $D_j=d_{q_{j,A}}-d_{q_{j,B}}$, $A_j=B_wD_j$, $I_j=PD_j$,
$K_j^{[3]}=K_{q_{j,A},q_{j,B}}^{[3]}$, and $G_a=P^3a$, $G_g=P^3g$.
Within each world $\norm{q_{1,W}-q_{0,W}}_{C^2}\le C\Delta$,
so \eqref{eq:boxKlip} yields
$\norm{K_1^{[3]}-K_0^{[3]}}_\infty\le C\Delta$.
Likewise \eqref{eq:C4}, with the fixed factors $2^k$ from time
rescaling, gives
\begin{equation}
 \norm{D_0}_{C^4}\le C,\qquad
 \norm{(D_1-D_0)/\Delta}_{C^4}\le C.
 \label{eq:boxD4}
\end{equation}
The second bound follows by rearranging $D_1-D_0$ as the difference
of the two within-world species differences, not by dividing two
unrelated bounds by $\Delta$.

An individual massive trace generally has $d_q''(0)=-2q(0)$,
so its zero extension need not be $C^4$. For $0<w<L$ the delayed
switch can therefore introduce an interior derivative jump even
though the prehistory value is known. At $w=L$ the switch is at the
right endpoint and the raw averaged trace has the required one-sided
derivatives from the left. In all cases the following uniform
construction avoids the issue. For each fixed species $q_j=\mu_j$
on the same calibrated inner collar $[0,r_c]$, $r_c>0$.
By the causal pair identity $D_j$ is identically zero there.
Thus both differences in \eqref{eq:boxD4} extend by zero through
zero as $C^4$ functions. Equivalently subtract the known same-species
reference trace before forming cross-species differences. If $v$ is
either extended difference, then
\[
 (B_w v)'(y)=\frac{v(y)-v(y-w)}w,\qquad
 (B_w v)^{(5)}(y)=\frac{v^{(4)}(y)-v^{(4)}(y-w)}w .
\]
All intermediate derivatives extend continuously, with one-sided
endpoint conventions. In particular
\begin{equation}
 \norm{A_0}_{C^5}\le C_w,\qquad
 \norm{(A_1-A_0)/\Delta}_{C^5}\le C_w .
 \label{eq:boxC5}
\end{equation}
No $C^3$ cap on the potentials is invoked.

By \eqref{eq:boxnorm}, $\norm{G_a}_\infty\le C\norm{I_0}_\infty$.
Subtract the two full identities \eqref{eq:boxtriple}:
\begin{align}
 \frac{I_1-I_0}{\Delta}(y)
 &=-2G_g(y)-\int_0^y G_g(x)K_1^{[3]}(y,x)\,\dd x\notag\\
 &\quad-\int_0^y G_a(x)
       \frac{K_1^{[3]}-K_0^{[3]}}\Delta(y,x)\,\dd x .
 \label{eq:boxgap}
\end{align}
The final kernel is uniformly bounded by the within-world gap
estimate. Gronwall and \eqref{eq:boxtelescope} give
\begin{equation}
 \norm{G_g}_\infty\le C_w\left(\norm{A_0}_\infty+
                  \norm{(A_1-A_0)/\Delta}_\infty\right).
 \label{eq:boxgapnorm}
\end{equation}
This estimate includes the nuisance remainder at full nonlinear order.

\subsection{Upper bounds: shared tags before interpolation}
For $n\ge5$ use the same equispaced tags for both species,
$y_i=ih$, $h=L/(n-1)$, $i=0,\ldots,n-1$.
Two worlds feasible for the same data have $|A_j(y_i)|\le2\delta$;
first form their normalized difference at the shared tags, so
$|(A_1-A_0)(y_i)/\Delta|\le4\delta/\Delta$.
Every point lies in the convex hull of five consecutive nodes.
On that hull the degree-four Lagrange basis terms are bounded by
$(4h)^4/h^4=256$ each. Repeated Rolle's theorem for the interpolation
remainder (zero at a node) gives, for $v\in C^5[0,L]$,
\begin{equation}
 \norm v_\infty\le1280\max_i|v(y_i)|
    +\frac{4^5h^5}{5!}\norm{v^{(5)}}_\infty .
 \label{eq:boxinterp}
\end{equation}
This includes the endpoints without extrapolation.
Apply it to $A_0$ and $(A_1-A_0)/\Delta$ using \eqref{eq:boxC5}.
The results are respectively $C_w(\delta+h^5)$ and
$C_w(\delta/\Delta+h^5)$. Subtracting species \emph{before}
interpolating is crucial: separate interpolation would generally
produce a remainder $h^5/\Delta$. By \eqref{eq:boxgapnorm} and
$\delta\le\Delta_0\delta/\Delta$ we have
\begin{equation}
 S:=\norm{P^3g}_\infty\le C_w(\delta/\Delta+h^5).
 \label{eq:boxS}
\end{equation}
For continuous averages the same argument directly gives
$S\le C_w\delta/\Delta$, since both sup bounds hold everywhere
and interpolation is unnecessary.

To recover geometry, let $r_*>0$ be the minimum collar width and
$N_2$ a fixed cap on $\norm{g''}_\infty$. Off the collars choose
$0<\ell\le 2r_*/3$. Three applications of the fundamental theorem
of calculus give
\begin{align*}
 &\frac{G_g(x+3\ell/2)-3G_g(x+\ell/2)+3G_g(x-\ell/2)-G_g(x-3\ell/2)}
 {\ell^3}\\
 &\qquad=\ell^{-3}\int_{[-\ell/2,\ell/2]^3}
       g(x+s_1+s_2+s_3)\,\dd s_1\,\dd s_2\,\dd s_3 .
\end{align*}
The linear Taylor term integrates to zero and the cube average of
$(s_1+s_2+s_3)^2$ is $\ell^2/4$. With the Taylor remainder bounded
by $N_2(s_1+s_2+s_3)^2/2$, this gives
\[
 |g(x)|\le 8S/\ell^3+N_2\ell^2/8.
\]
Choose $\ell$ proportional to $S^{1/5}$ for small positive $S$,
use the fixed cap for large $S$, and differentiate the clean
primitive if $S=0$. On the collars $g=0$. Hence
$\norm g_\infty\le C\min\{1,S^{2/5}\}$ and
$|\Omega_A-\Omega_B|=|g|/(\Omega_A+\Omega_B)\le C|g|$.
Using $h^2\asymp n^{-2}$ and
$(u+v)^{2/5}\le2^{2/5}\max(u^{2/5},v^{2/5})$ proves the desired
diameter and therefore the upper bound by selecting a feasible
world (arbitrary output on infeasible data). For finite data a Borel
alternative is to enumerate a countable $C^2$-dense subset of the
admissible prior and take the first member with strict residual
less than $\delta+\Delta n^{-5}$. Such a member exists for feasible
data by forward continuity and the strict residual tests are Borel.
Its additional tolerance only adds $O(n^{-5})$ in \eqref{eq:boxS}.
For $1\le n\le4$ a bounded fixed output works after enlarging
$C_w$, since the clipped rate is at least $1/16$.

At zero noise in the continuous contract apply \eqref{eq:boxtelescope}
and \eqref{eq:boxnorm} separately to both same-species differences:
$P^3(q_{j,A}-q_{j,B})=0$ implies equality of the potentials by
three clean derivatives. Algebra gives $b=(q_1-q_0)/\Delta$,
$\Omega=\sqrt b$, $V=q_0/b-\mu_0$. This proves uniqueness, not a
finite noisy $V$ error theorem.

\subsection{Physical noise alternatives and exact finite aliases}
Fix $x_*$ and $h_*>0$ with $[x_*-h_*,x_*+h_*]$ strictly inside the
free target/slack region and $h_*\le1$ in fixed units.
Choose real $\psi\in C_c^\infty(-1,1)$ with $\psi'''\not\equiv0$.
For $0<h\le h_*$ set
\begin{equation}
 g_h(x)=\alpha h^2\psi'''((x-x_*)/h),\qquad
 P^3g_h(x)=\alpha h^5\psi((x-x_*)/h).
 \label{eq:boxbump}
\end{equation}
The equality is exact: the third derivative is $g_h$ and the
three initial values vanish. In particular the moments against
$1,x,x^2$ vanish; the primitive is compactly supported even after
completion of the bump. The derivative bounds of order $0,1,2$
are respectively $\alpha h^2\norm{\psi'''}_\infty$,
$\alpha h\norm{\psi^{(4)}}_\infty$, and
$\alpha\norm{\psi^{(5)}}_\infty$.
For a flat or smooth admissible slack base $(b_*,V_*)$ use the
exact physical compensation
\begin{equation}
 b_h=b_*+g_h,\quad \Omega_h=\sqrt{b_h},\quad
 V_h=\frac{b_*(\mu_0+V_*)}{b_h}-\mu_0.
 \label{eq:boxcomp}
\end{equation}
One fixed sufficiently small $\alpha>0$ makes the positive
square-root and reciprocal maps uniformly $C^2$-Lipschitz on the
perturbed range, preserving all fixed caps, collars and exterior
by slack. The first total mass squared is the positive ratio
in \eqref{eq:boxcomp}, and the second adds $\Delta$; the fixed
positive lower bound is preserved by slack. The nuisance is the
same for both species within this world. Exactly,
$q_{0,h}=q_{0,*}$ and $q_{1,h}=q_{1,*}+\Delta g_h$.
Species zero is thus unchanged even at the point-read level.
By \eqref{eq:boxnorm} and \eqref{eq:boxtelescope},
\begin{equation}
 \norm{B_w(d_{q_{1,h}}-d_{q_{1,*}})}_\infty
 \le \frac{2(2+B_*L)\alpha\norm\psi_\infty}{w}\Delta h^5
 =C_{b,w}\Delta h^5 .
 \label{eq:boxnoise}
\end{equation}
The bound includes all completed nonlinear tails and all window
shifts, not a claim of compactly supported response.
At a point in $T$ where $|\psi'''|$ is maximal, the geometry
separation is at least $c_b h^2$ with
$c_b=\alpha\norm{\psi'''}_\infty/(2\Omega_{\max})$.
For $\delta>0$ set $h=\min(h_*,(2\delta/(C_{b,w}\Delta))^{1/5})$.
The midpoint of both true records is legal under the error cap
in both worlds, also on every finite list. The worst error is
at least $c_b h^2/2$, which is at least a fixed positive
multiple of $\min\{1,(\delta/\Delta)^{2/5}\}$. For $\delta=0$
this noise term is zero. Clipping handles saturation without
leaving the physical prior.

For the independent finite-menu obstruction fix arbitrary lists
of lengths at most $n$. Divide a closed length-$d$ interval inside
the free target/slack region into $n+1$ equal cells with centers
$x_k$. Put $\ell=d/[4(n+1)]\le1$ after reducing $d$ once if needed.
Choose $\phi\in C_c^\infty(-1,1)$ nonnegative with
$\phi(0)=\norm\phi_\infty=1$, and for $\theta$ on the boundary of
$[-1,1]^{n+1}$ define
\[
 g_\theta(x)=\alpha_0\ell^2
        \sum_{k=1}^{n+1}\theta_k\phi((x-x_k)/\ell).
\]
The supports are disjoint, so the derivative sup bounds are
$\alpha_0\ell^2$, $\alpha_0\ell\norm{\phi'}_\infty$ and
$\alpha_0\norm{\phi''}_\infty$, independently of $n$.
Use \eqref{eq:boxcomp} with $g_\theta$ and sufficiently small
fixed $\alpha_0$; it preserves the same physical constraints and
exact $q_0$ invariance for all coefficients. Map $\theta$ to the
true second-species averaged values on its own predetermined list,
padding with zeros to $\R^n$. The map is continuous by \eqref{eq:C4}
and $\norm{B_w}\le1$ in sup norm. The cube boundary is
antipodally homeomorphic to $S^n$ via $u\mapsto u/\norm u_\infty$,
with inverse $\theta\mapsto\theta/\norm\theta_2$.
Borsuk--Ulam \cite{Borsuk} gives antipodes with identical image.
Their first-species records agree automatically on its arbitrary
list. At a center with $|\theta_k|=1$ the two conformal factors
differ by at least $\alpha_0\ell^2/\Omega_{\max}$.
Consequently their common exact record forces worst error at least
$\alpha_0 d^2/(128\Omega_{\max}n^2)$, since
$\ell^2=d^2/[16(n+1)^2]\ge d^2/(64n^2)$.
Repeated or unequal tags and small budgets are included. The
worlds may depend on the list and gap, but the constant does not.
This exact equality is not a linearized alias, and is not a
lower bound for a randomized or adaptive menu.

Combining the two obstructions uses
$\max(n^{-2},\min(1,u))=\min(1,\max(n^{-2},u))$ for $u\ge0$.
Together with the upper bound this completes Theorem~\ref{thm:boxcar}.

\subsection{Independent rational normalization diagnostic}
For constant positive $q=m$ and $p=k$, solve the Laplace-transformed
half-line wave equation with decaying solution and ramp boundary
transform $1/\zeta^2$. As in Section~\ref{sec:diagnostic},
$\widehat F_m=(\zeta-\sqrt{\zeta^2+m})/\zeta^2$. The convergent
binomial time series (termwise Laplace inversion for large positive
$\zeta$) gives
\[
 I(y)=\sum_{j\ge1} c_j(m^j-k^j)y^{2j+1},\qquad
 c_j=-{1/2\choose j}\frac{2^{2j}}{(2j+1)!}.
\]
The first six exact coefficients are
\[
 -\frac13,\quad\frac1{60},\quad-\frac1{1260},\quad
 \frac1{36288},\quad-\frac1{1425600},\quad\frac1{74131200}.
\]
The cubic term is $-2P^3(m-k)$. To check the nonlinear terms
independently, the first two homogeneous terms in the characteristic
Neumann series are $-m(u-v)/2$ and $m^2uv(u-v)/4$.
Inserting them into the fixed-simplex formulas gives the degree-three
and degree-five terms in $E$:
\begin{align*}
 E_3&=-x(m+k)(x-y)^2,\\
 E_5&=-x(x-y)^3[(m^2+k^2)(x+y)+4mkx]/12 .
\end{align*}
In particular $4mkx$ comes from the tail--tail integral.
Applying $J=\partial_x^2E$ and \eqref{eq:boxK} to these two terms gives
\begin{align*}
 K^{[3]}_1&=(m+k)(6y-8x),\\
 K^{[3]}_3&=-(x-y)[(m^2+k^2)(3x^2-2xy)\
 &\hspace{38mm}+mk(10x^2-10xy+2y^2)].
\end{align*}
The respective signed integrals
$-\int_0^y (m-k)x^3 K^{[3]}_i(y,x)\,\dd x/6$
are $(m^2-k^2)y^5/60$ and $-(m^3-k^3)y^7/1260$,
matching the independent Laplace series through the first
order at which the tail--tail term contributes.
The full averaged difference is
\[
 \frac1w\sum_{j\ge1}c_j(m^j-k^j)
      [y^{2j+1}-(y-w)_+^{2j+1}].
\]
This also checks the round-trip factor, the negative cubic
coefficient, the fixed average denominator and the causal telescope.
The package's exact rational checker derives the coefficients by
both routes and verifies the signed identities and telescoping at
rational test arguments; no numerical simulation is used.
The unequal constant masses in this diagnostic do not have
matching same-species collars and are not the physical lower-bound
alternatives.

\subsection{Position relative to boxcar inversion and physical units}
Johnstone and Raimondo \cite{JR} study periodic boxcar deconvolution
with white Gaussian noise and Fourier multipliers
$\sin(\pi j a)/(\pi j a)$, where rational widths give missing
frequencies and irrational widths entail small divisors.
Their Section 5.1 explicitly discusses nonperiodic compact-support
deconvolution and a finite sum of shifted derivatives of the
convolved data. Thus neither shifted-sum inversion nor the absence
of periodic arithmetic obstructions in an initial-value problem is
claimed as new. Here calibrated zero history and the finite causal
interval permit the sum \eqref{eq:boxtelescope} for an anchored
primitive without differentiating a noisy average. The contribution
is the model-specific nonlinear signed third-primitive estimate,
gap-normalized smoothness and sharp physical minimax law, not a
general boxcar inversion theorem. The rate exponent is the usual
balance of two smooth derivatives against three integrations.
No periodic statistical minimax result is imported.

In length-time $t=c\tau$, the trailing width in proper time is
$2w/c$; the variable change $\dd y=(c/2)\dd\tau$ cancels the
normalization factor. For a known nonzero reduced ramp slope $A$,
a bounded error $\eta$ in the normalized physical radial-derivative
average maps by \eqref{eq:cal} to normalized error $R\eta/|A|$.
Under $x=L\xi$, $t=L\vartheta$ the gap is $L^2\Delta$ and the
dimensionless width $w/L$, so the error-to-gap ratio is
$R\eta/(|A|L^2\Delta)$, with no extra factor of $2$ or $w$.
At fixed width and for small geometry error $\varepsilon$,
the deterministic law requires physical average error of order
at most $|A|L^2\Delta\varepsilon^{5/2}/R$ and order
$\varepsilon^{-1/2}$ tags per species up to fixed constants.
The parameter $\Delta$ is a mass-squared gap, not a rest-mass gap.
These are stipulations for a normalized scalar average oracle,
not a hardware or bandwidth prediction.
No joint shrinking-width crossover, unknown prehistory theorem,
other window shape, or adaptive/randomized finite-exposure
sampling theorem is established.

\section{Interpretation, calibration and scope}\label{sec:meaning}
For point readout, in the shrinking-error regime the minimax law says that conformity amplitude $\varepsilon$ in the fixed target can be resolved uniformly at calibrated trace error of order $\Delta\varepsilon^2$ (up to fixed dimensional and prior-dependent constants). Above a fixed ratio of trace noise to mass-squared gap there is a nonvanishing prior-scale ambiguity. The mechanism is the exact linear gap factor at the double-primitive level, followed by the $C^2$ interpolation cost of losing two integrations. It is not merely a restatement of noiseless identifiability.
For finite predetermined tags, Theorem~\ref{thm:finite} adds the independent floor $n^{-2}$ even at zero noise. The shared equally spaced grid samples at proper times $2Li/[c(n-1)]$ in dimensional units ($i=0,\ldots,n-1$). The same noise scale suffices provided $n$ is at least a fixed multiple of $\varepsilon^{-1/2}$ per species; the deterministic sample requirement is not a statistical cost. Theorem~\ref{thm:gaussian} gives the separate hard total scalar-budget law under the stipulated independent Gaussian model. Its finite and statistical terms cross at \eqref{eq:statcrossover}, and the small expected-loss cost is \eqref{eq:statcost}. Theorem~\ref{thm:adaptive} proves the same statistical order for arbitrary randomized adaptive policies at positive noise in its specified statistical regime. The fixed-list finite floor is not a lower bound established for that enlarged class.

To make the dimensional factors explicit, use length-time $t=c\tau$ if $\tau$ is proper time at the calibrated sphere and $c$ is the speed of light. In the reduced equation $q,\mu_j,V$ have units of inverse length squared; for the standard mass term $\mu_j=(M_jc/\hbar)^2$. Suppose the actual reduced ramp has known nonzero slope $A$ in length-time, so $f(t)=At$ before taper. A physical sup error $\eta$ in the normal derivative of $\Phi_j$ becomes $R\eta$ in $w_x$ under \eqref{eq:cal}. Divide the known calibrated trace by $A$ (using $|A|$ for error). Rescale $x=L\xi$, $t=L\theta$, and $w=AL\bar w$, giving unit ramp $\bar w(0,\theta)=\theta$, potential $L^2q$, mass gap $L^2\Delta$, and trace uncertainty $R\eta/|A|$. The dimensionless ratio in \eqref{eq:rate} is therefore
\begin{equation}
 \frac{R\eta}{|A|L^2\Delta}.
\end{equation}
Here the constants refer to the resulting fixed dimensionless caps, geometry, and target. This is a calibration identity, not a predicted detector sensitivity. In these variables the observation ends at proper time $2L/c$ and resolving a small amplitude $\varepsilon$ corresponds to a physical noise scale of order $|A|L^2\Delta\varepsilon^2/R$ within this model. For nearby rest masses the gap is $\Delta=(c/\hbar)^2(M_1-M_0)(M_1+M_0)$, not the rest-mass difference alone. If instead $\eta$ denotes a stipulated per-reading Gaussian standard deviation of the physical radial derivative (with independent errors), the identical calibration converts it to dimensionless standard deviation $R\eta/|A|$ and dimensionless gap $L^2\Delta$. The information scale in Theorems~\ref{thm:gaussian} and \ref{thm:adaptive} becomes
\begin{equation}
 M=N\left(\frac{|A|L^2\Delta}{R\eta}\right)^2 ,
 \label{eq:statcal}
\end{equation}
with $M=\infty$ at zero noise. This expression uses mass squared and the known slope; it is only a conversion of the stipulated scalar statistical model. No numerical apparatus parameters are assumed.

For the fixed causal finite-exposure experiment, Theorem~\ref{thm:boxcar} replaces the deterministic noise exponent $1/2$ by $2/5$ while retaining the exact fixed-list $n^{-2}$ floor. Its calibration and fixed-width boundary are stated in Section~\ref{sec:boxcar}. All Gaussian statements remain specific to actual point readouts.

Several limits of the result are essential.
\begin{itemize}[leftmargin=*]
 \item The recovered object is the true conformal factor within a fixed, static, spherically symmetric coordinate gauge whose collar calibration is trusted. This is not metric recovery modulo arbitrary diffeomorphisms, a tensor metric theorem, or a statement about arbitrary spacetimes.
 \item Theorem~\ref{thm:main} concerns the continuous trace; Theorem~\ref{thm:finite} concerns predetermined scalar tags of that same trace with deterministic bounded error per tag. Theorem~\ref{thm:gaussian} concerns fixed deterministic lists with a hard total count and independently stipulated Gaussian error. Its budget counts scalar values, not physical shots. Theorem~\ref{thm:adaptive} covers randomized adaptive menus with fresh positive Gaussian noise in the stated statistical regime; it does not extend the fixed-design exact floor to that class. Whether a matching adaptive/randomized finite floor holds at zero noise or in the sampling-dominant regime is left open. Theorem~\ref{thm:boxcar} covers only the specified fixed-width causal averaged scalar readings under bounded deterministic error; it does not transfer any Gaussian or adaptive point-readout theorem to finite exposure. No theorem quantifies physical bandwidth-limited detectors, detector dynamics or quantum readouts. The finite theorems give conformal-factor error, not finite noisy reconstruction of $V$.
 \item There is one prescribed ramp per mass, a shared within-world scalar nuisance, and no measured impulse response, angular data, independently calibrated nuisance, or late-time observations.
 \item A thin prior without the compensated perturbation direction may have a different lower bound. A target consisting only of fixed collars has zero error. The upper bound uses only the stated $C^2$ caps and positivity; the lower bound needs slack and an open free target interval.
\end{itemize}
Thus the established statement is sharp in the prescribed mathematical-physics model. The causal transformation and inverse spectral connections in the cited literature are not claimed as original. The particular continuous-ramp norm equivalence and its use in the two-mass common-nuisance minimax question, together with the gap-uniform finite-tag law and compensated exact finite-menu aliases, the sharp fixed-design joint Gaussian law with its nonlinear localization and hard budget, the statistical logarithm under arbitrary randomized feedback, and the sharp fixed causal-average geometry law are the focus here; an exhaustive novelty survey has not been performed.

\paragraph{Reproducibility.}
The proof is analytic and contains its own verification steps. The constant-positive-potential diagnostic in Section~\ref{sec:diagnostic} requires only elementary Laplace algebra and the binomial series. The third-order corner check in Lemma~\ref{lem:regularity}, the fixed-simplex kernel derivative, and the explicit compensated bump family supply further analytic checks; the existence of an antipodal coefficient follows from Borsuk--Ulam, not from a numerical search. The Gaussian theorem adds a compact second-primitive construction with an exact nonlinear tail estimate, integer averaging, measurable approximate selection and relative-entropy packing; all these are proved here. The adaptive theorem adds the explicit spatial derivative of the full pair kernel, dense extra-moment compensation, joint likelihood comparison and posterior-product martingale converse. The finite-exposure theorem adds the signed third-primitive identity and the independent constant-potential rational checks through the tail--tail order. The companion checker reproduces these diagnostic coefficients and tests the causal sum; it is not a numerical certificate of the minimax theorem. No simulation, data set or measured experimental record is used.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}